\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage[letterpaper,margin=1.18in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154677}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={David Ganz},pdftitle={Exact
signed counting for tensor isomorphism over finite fields}]{hyperref}
\usepackage{bookmark}
\newcommand{\SPP}{\mathsf{SPP}}
\newcommand{\Gap}{\mathsf{GapP}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\F}{\mathbb F}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Syl}{\operatorname{Syl}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\title{Exact signed counting for tensor isomorphism over finite fields}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a single polynomially verified signed sum that equals the decision
bit for isomorphism of dense tensors over explicitly presented finite
fields. The characteristic is supplied in binary. The same construction
allows repeated spaces, duals and simultaneous equations on products of
determinants, placing both ordinary and special-linear tensor isomorphism
in $\SPP$. The key step is to attach a second order test to a Sylow
subgroup of a hidden matrix group. Its normalizer index gives a
computable residue even when the prime is exponentially large. A correction
evaluated on explicit integer labels then recovers the exact gap. We
prove a general criterion in terms of intersections with translates of
units of products of fields. For tensor actions these intersections reduce
to simultaneous monomial equations. We also give a direct construction
on the associated graded representation and obtain consequences for
systems of forms and finite-dimensional algebras.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}

Consider two arrays of the same format over a finite field. How many
changes of bases carry one to the other? If there is even one, their number
is the order of a stabilizer. In particular the parity of the most obvious
witness count can be zero on both positive and negative instances. Even
for a single three-tensor, a change on two slots by reciprocal scalars
already gives a systematic multiplicity. Removing these scalars still leaves
arbitrary symmetries of the data.

We ask for a different kind of count. A witness may carry either sign,
but the total should be the \emph{integer} one on every positive instance.
The verifier should handle small and large characteristics by the same
algorithm. For example, one may include an equation forcing a particular
product of determinants to be a nonsquare, without first enumerating the
possible determinants on the stabilizer.

\begin{theorem}[Tensor comparison]\label{thm:TI}
There is a deterministic polynomial-time predicate with values in
$\{-1,0,1\}$ and polynomial witness length whose sum is exactly the
decision bit for the following problem.
\begin{itemize}
\item The field $k$ is specified by a binary prime $p$ and a dense monic
irreducible polynomial over $\F_p$ of positive degree.
\item A list of based $k$-spaces and two corresponding lists of dense
tensors are given. Each tensor slot names a space or its dual. A single
change of basis acts in every occurrence of that space.
\item The change of bases must carry the first list to the second and may
be subject to any list of equations
\[
                   \prod_i \det(g_i)^{e_i}=\delta ,
                 \qquad e_i\in\mathbb Z,\quad\delta\in k^\times.
\]
The exponents are binary integers. The input length charges every
dimension, every slot and every entry.
\end{itemize}
In particular $\TI_{\rm fin},\TI_{\rm SL,fin}\in\SPP$, with variable
field, variable order and no promise on the stabilizer.
\end{theorem}

Ordinary three-tensor comparison uses three independent spaces and
no equations. For special-linear comparison we require one equation
$\det g_i=1$ for \emph{each} space. A single equation on their product
would generally give a different problem. More generally the slots can
carry specified Frobenius twists, as detailed in Section~\ref{sec:apps}.

The theorem has an immediate consequence for the class defined using
polynomial-time Turing reductions to tensor isomorphism over a finite
field, in the sense of Grochow and Qiao~\cite[Definition 3.1]{GQ}. The
class is contained in $\SPP$. This follows from the exact simulation of
transcripts recalled below. Also the same signed predicate gives a
normalized count modulo every integer greater than one. This works even
when the modulus is supplied in binary. We obtain no reduction from
special-linear to ordinary comparison, the separate question raised by
Chen et al.~\cite[Question 1.9]{CGQTZ}.

\subsection{The matrix group statement}

Write $q=|k|$, $V=\bigoplus_i V_i$, $n=\dim_k V$ and
\[
                 G=\prod_i\GL(V_i),\qquad
                 R=\prod_i\End_k(V_i).
\]
Regard $G$ as the units of $R$. An algebra considered inside $R$ always
has the same identity. A \emph{section test} uses a commutative reduced
$k$-subalgebra $A\subset R$, given by a basis, and an element $r\in G$.
Such an $A$ is a product of finite extension fields. Its group of units
has order prime to $p$.

We say a bit is \emph{available} if it has a uniform polynomial signed
sum equal to that bit on every promised input. A polynomial-length
string is available when its bits are available uniformly in the position.
The next result isolates the group theory from the equations defining
an orbit.

\begin{theorem}[Matrix cosets]\label{thm:matrix}
Let $H\le G$ and suppose $X$ is empty or a translate $gH$. Assume
membership in $H$ and $X$ is available and that the following three
quantities are available uniformly for section tests.
\begin{equation}\tag{S}\label{eq:sections}
 |H\cap A^\times|,\qquad
 [H\cap r A^\times\ne\varnothing],\qquad
 [X\cap r A^\times\ne\varnothing].
\end{equation}
Then $[X\ne\varnothing]$ is available. The statement holds for promise
problems and requires no generators for $H$.
\end{theorem}

The test on $H$ is part of the hypotheses even if $X$ is empty. For
tensor comparison $H$ is defined by fixing the source tensors and
replacing all determinant targets by one. If $g\in X$ then $g^{-1}X=H$.
All membership tests are immediate on dense data. Section~\ref{sec:scalars}
proves the hypotheses on sections by computations with unique transcripts,
including in large characteristic. Section~\ref{sec:bounded} shows also
that when $p$ is polynomially bounded, membership in a promised matrix
coset alone suffices to place nonemptiness in $\SPP$.

\subsection{Idea of the proof}

Put $h=|H|$. Suppose first that we knew how to sign and count the
$\ell$-subgroups of $H$, for any prime $\ell$, so that only Sylow
subgroups contribute. Counting right multiplication orbits in $X$ then
leaves the factor $u=h/\ell^{\nu_\ell(h)}$ on a positive instance. The
number of Sylow subgroups is one modulo $\ell$, so this already gives a
unit modulo $\ell$. For small $\ell$ one can raise a count to the
$(\ell-1)$st power. Doing this by independent witnesses at a prime
with hundreds of bits would have exponential cost.

For such a prime we keep track also of
\[
                 v=[N_H(P):P],\qquad P\in\Syl_\ell(H).
\]
The congruence $u\equiv v\pmod\ell$ gives the needed inverse as soon
as the correct $v$ has been isolated. We implement this step by a
second, nonrecursive count on a quotient of the normalizer. It has two
roles. It identifies $v$ and it certifies maximality of the outer
subgroup in an alternating sum. Its multiplicity is an explicit power
of $v$, so we can still predict the residue.

This gives a separate gap congruent to the desired bit at each prime
dividing $|G|$. We combine them into a single gap $B$ correct modulo a
sufficiently divisible integer. A further product of local counts singles
out a unique surviving list of labels. On that list we can calculate
both its multiplicity and the \emph{exact integer value} of $B$. This
allows a correction by ordinary integer arithmetic on each guessed
list. The difference between knowing a residue and having a single exact
gap is precisely the point of this last step.

\paragraph{Outline.}
Sections~\ref{sec:setup}--\ref{sec:arith} prove the counting identities
and reduce the theorem to specific local counts. The intervening
algebraic work is organized by the prime involved. Defining and small
primes use canonical descriptions of subgroups. Large primes different
from the characteristic use algebras in place of generators. The
normalizer quotient in defining characteristic requires a separate
argument for lifting through a flag. After proving
Theorem~\ref{thm:matrix}, we prove Theorem~\ref{thm:TI} and give applications.
An appendix supplies a second tensor-specific proof of the lifting step.

\subsection{Related work and scope}

The definition and closure properties of $\Gap$ and $\SPP$ are due to
Fenner, Fortnow and Kurtz~\cite{FFK}. The question of what one can
divide in a gap computation is delicate~\cite{TTW}. All divisions used
for the final correction here have explicit numerators and denominators
on one branch. Arvind and Vinodchandran~\cite{AV} developed a group
description of counting problems, and Vinodchandran~\cite{V} studied
solvable black-box groups. The graph isomorphism theorem of Arvind and
Kurur~\cite{AK} provides an important precedent for coset representatives
and subgroup recovery using small gaps in permutation groups.

There is a size obstruction to directly using a faithful permutation
action of our ambient group. In $\GL_n(3)$, $n\ge2$, take the elementary
abelian subgroup of first-row shears. A faithful complex permutation
module has a nontrivial character of this subgroup on restriction.
The lower-right $\GL_{n-1}(3)$ acts transitively on the nontrivial
characters. All $3^{n-1}-1$ must occur, giving the same lower bound on
the permutation degree. This argument concerns faithful representations
only. In particular it leaves reductions between decision problems open.

Canonical subgroup lists in permutation groups go back to work including
Hulpke and Linton~\cite{HL}. See Pak~\cite{Pak} and Pak and Zhang
\cite[Sections 10.1--10.2]{PZ} for counting applications. Algorithms for
solvable matrix groups, including the role of primes in the running
time, were developed by Luks~\cite{Luks}. We will only have a membership
test for the surrounding group. Where we guess any generating list,
we must show uniqueness after verification. Even a correct algorithm
producing \emph{some} generating list for each group would require
additional care in a signed count.

Our normal-chain cancellation is a specialization of Steinberg's
matching~\cite[Proposition 3.1]{St}. It belongs to the theory of the
orbit space of the subgroup complex developed by Webb~\cite{Webb}
and Symonds~\cite{Sym}. Jacobsen and M{\o}ller~\cite{JM} study related
Euler characteristics for categories of prime-power subgroups.
We give the short argument below to track a fixed initial term and a
restriction on the family of subgroups that can be coded.

Goenka and Thakkar~\cite[pp.~2--3]{GT} discuss counting Sylow cosets for
definable graph canonisation. Their bibliography lists a companion
manuscript entitled \emph{Graph and Tensor Canonisation by Modular Counting}.
We were unable to inspect that companion separately. We claim no priority
relative to it. The result proved here concerns one integer-valued gap
for the decision problem.

An unpublished companion manuscript by the author,
\emph{Group isomorphism in SPP. Solvable groups, permutation groups and
their quotients}, also uses the normalizer counts and the integer
normalization in Sections~\ref{sec:flags}--\ref{sec:arith}. That work
develops matrix selection for group extensions, including products in
different characteristics. The present single-field proof is independent
of its group isomorphism results. We give all the shared arguments needed
here, along with the section algorithms for tensor actions.

A different complexity measure is deterministic running time. For
example, Qiao and Zhang~\cite{QZ} give a $q^{O(n)}$ bound for
$n\times n\times n$ tensors over $\F_q$. Recent work on almost-all
inputs and ordered quadratic tuples addresses other settings
\cite{Almost,Quadratic}. The bit model here permits arbitrary slice
mixing and arbitrary stabilizers. Our proof gives neither a deterministic
polynomial-time comparison algorithm nor a canonical form.

\section{Signed computations and finite fields}\label{sec:setup}

For a string $I$ of length $N$, a signed computation gives
\[
             f(I)=\sum_{y\in\{0,1\}^{P(N)}} w(I,y),
                \qquad w(I,y)\in\{-1,0,1\},
\]
where $P$ is a polynomial and $w$ is deterministic polynomial time.
This is the signed-predicate description of $\Gap$. A language belongs
to $\SPP$ precisely when its characteristic function has such a
description~\cite{FFK}. Malformed tensor inputs are negative. We check
dimensions and all list lengths before allocating arrays. We discard
arrays with a zero-dimensional slot and remove zero-dimensional spaces
after interpreting their determinants as one. Scalar arrays must agree.
When $n=0$ the remaining determinant checks are immediate. In what follows
$n\ge1$ and all named spaces have positive dimensions.

\begin{lemma}[Composition]\label{lem:bits}
Polynomial sums, sums over polynomial-length indices and products of
polynomially many uniformly given gaps are gaps. A deterministic
polynomial-time calculation with available bits can be used within
a signed computation. This remains true if the bits are promised correct
only on truthful prefixes of the calculation.
\end{lemma}
\begin{proof}
Guess one summation index, or a list of independent witnesses for a
product, multiplying signs. For an explicit integer multiplier $d$ use
its sign and one binary tag in $[0,|d|)$. Fix polynomial bounding lengths
and require unique zero padding of every unused position. For a calculation
with bit queries, guess the transcript. For an answer one include an
independent factor giving the bit, and for zero use one minus this
factor. All later control depends only on the guessed answers and the
original branch data. After summing over private factor witnesses the first
wrong answer annihilates the entire branch. The correct transcript has
factor one. Use uniform polynomial caps even for calculations with false
prefixes. In particular an invalid guessed dimension may never trigger an
exponential loop. We only compose a bounded number of levels of these
constructions. Ordinary loops with polynomially many bit queries at a
given level use fresh private witnesses at that level.
\end{proof}

An important special case is a total auxiliary operation with a unique
polynomial-time checkable transcript on each input. Its output bits can
be used directly by including that transcript on the branch. A failed
verification contributes zero, even when the algorithm would next negate
the result of the operation. A \emph{verified} negative mathematical
answer is an ordinary answer and has a unique transcript of its own.

\subsection{Field conventions}
Fix coordinate orders on all spaces and order encodings lexicographically.
Choose subspace bases by reduced row echelon form and solve consistent
linear systems by setting the free variables to zero in the specified
order. In particular no choice of a basis of a guessed subspace is counted.
Standard finite-field facts used below may be found in Lidl and
Niederreiter~\cite{LN}.

For the input field use a binary prime $p$ and a dense monic irreducible polynomial
of positive degree. Check primality by Agrawal, Kayal and Saxena~\cite{AKS}.
Over a field of size $Q$, a monic polynomial of degree $d$ is irreducible precisely
when it divides $Z^{Q^d}-Z$ and is relatively prime to each $Z^{Q^{d/r}}-Z$
for primes $r\mid d$. The first polynomial is squarefree with factors of degrees
dividing $d$. The exclusions remove all proper divisors. Use modular powering
and trial division on the explicit degree.

When factoring a nonzero polynomial of polynomially bounded degree, certify
its complete sorted list of distinct monic irreducible factors with positive
multiplicities. Check the product with the leading coefficient. Treat zero separately.
Require sorted prime factorizations of positive integers of polynomial bit length
when needed, verifying primality, exponent bounds and the full product. Unique
factorization and canonical lengths and padding ensure multiplicity one. Finding
these lists deterministically is unnecessary.

For a commutative reduced finite algebra over a field of size $Q$, compute the
fixed space of $Q$th powering. It consists of one ground-field coordinate on
each field factor. Split multiplication by its echelon basis simultaneously
into eigenspaces using the certified lists. This separates the factors, giving
idempotents and field models by linear algebra. Apply this also to tensor products
of fields over a common subfield, which are reduced by separability, and to
the split centers in the rotation proof.

For a prime $\ell\le n$ different from the characteristic, set $a=\max_{1\le
i\le n}\nu_\ell(q^i-1)$. When $a>0$ adjoin a root of the first factor of the
prime cyclotomic polynomial in the sorted monic factorization. Repeatedly replace
the chosen root $\zeta$ by a root of the first irreducible factor of $Z^\ell-\zeta$,
adjoining it when necessary, until the order reaches $\ell^a$. At every adjoining
use the quotient by the chosen monic factor, with root the residue class of
$Z$ and the ordered power basis. A linear factor gives the unique root in the
existing field. Each next root generates the whole tower over the original field
since the previous one is its power. The degree divides any $i$ for which the
new order divides $q^i-1$, hence is at most $n$. This supplies both the scalar
group generator and the splitting field for all eigenvalues of $\ell$-power
order and degree at most $n$. Use this rule also with an explicit larger representation
dimension in place of $n$.

All factor lists are required to have exact leading coefficients and
positive multiplicities bounded by the degree or integer bit length,
as appropriate. Polynomial arithmetic in the tower uses multiplication
tables or the successive power bases. One may flatten each tower by
linear algebra. The tower degree, including the prime-field degree, is
polynomial in the charge for the data. A factorization yielding a
linear factor specifies the actual root, with no independent root guess.
In particular the method makes no deterministic polynomial-time
factorization assumption.

\subsection{Orders and conventions on cosets}

Take $L$ to be the bit length of $|G|$, obtained from
\begin{equation*}
 |\mathrm{GL}_m(q)|=q^{m(m-1)/2}\prod_{j=1}^m(q^j-1).
\end{equation*}
Let $\Pi$ consist of the distinct prime divisors of $|G|$ together with 2, and
$t=|\Pi|$. Obtain this list once by the uniquely verified factorization rule
in the preceding subsection. Thus $1\le t\le L+1$. All guessed numbers and lists
use canonical lengths and zero padding. The extra prime two avoids a separate
empty product when $|G|=1$.
For an integer $d>0$ let $\nu_a(d)$ be its valuation at the prime $a$,
and $d_{a'}=d/a^{\nu_a(d)}$. For a finite abelian group $K$, $K_a$ denotes
its unique Sylow $a$-subgroup. Subgroups of order one are allowed
throughout.

A right multiplication orbit of $K$ through $g$ is $gK$, a left coset.
We write $Y/K$ for the set of these orbits in a right $K$-stable set $Y$.
The notation requires no normality. All actions on changes of bases by
multiplication are free. Thus a decoration by an orbit in $Y$ has
multiplicity $|Y|/|K|$ if we exhibit exactly one accepted code per orbit.
In particular the set $X$ is stable under right multiplication by every
subgroup of $H$.

\section{Sylow subgroups from signed flags}\label{sec:flags}

\begin{lemma}[A weighted normal-chain identity]\label{lem:flag}
Fix a prime $a$ and a finite group $D$. Consider strict flags of $a$-subgroups
\begin{equation*}
 \mathcal F=(K=K_0<K_1<\cdots<K_b)
\end{equation*}
in which every term is normal in the largest term, including the singleton flag.
Allow $K=1$. Write $J_{\mathcal F}=\bigcap_i N_D(K_i)$. In particular $K_b\le
J_{\mathcal F}$. For each fixed $K$ we have
\begin{equation*}
 \sum_{\mathcal F\text{ starting at }K}(-1)^b[J_{\mathcal F}:K]
 =
 [K\text{ Sylow in }D]\,[N_D(K):K].                         \tag{1}
\end{equation*}

\end{lemma}
\begin{proof} Under conjugation by $N_D(K)$ each orbit of flags has total unsigned
weight $[N_D(K):K]$ by orbit-stabilizer. The following is the matching of Steinberg~\cite[Proposition
3.1]{St} with the initial term held fixed. If $K_b$ is not Sylow in $J_{\mathcal
F}$, append a Sylow subgroup of $J_{\mathcal F}$ containing $K_b$. It normalizes
every earlier term. Its choice is unique up to conjugation in $J_{\mathcal F}$.
In the new flag it is Sylow in the new joint normalizer.

Conversely, if $b>0$ and $K_b$ is Sylow in $J_{\mathcal F}$, delete it. In the
joint normalizer of the prefix, $K_b$ is still Sylow. Otherwise a larger $a$-group
there containing $K_b$ has a normalizer of $K_b$ strictly larger than $K_b$,
contradicting the hypothesis. Here we used the normalizer property of a finite
$a$-group, which follows by induction on passing to its center quotient when
the center is contained in the proper subgroup, and by adjoining the center
otherwise. Thus deletion inverts the append operation on orbits. The only unpaired
possibility is $b=0$ with $K$ Sylow in its own normalizer. By the same normalizer
property this is equivalent to $K$ Sylow in $D$. This proves (1).

\end{proof}

\paragraph{Restricted families.} We also need (1) when all Sylow $a$-subgroups
are abelian and we retain a conjugation-invariant family containing \textbf{all
Sylow subgroups} but possibly omitting other terms. Use only flags in the family.
A Sylow subgroup of $D$ containing $K_b$ then centralizes all terms. Consequently
the Sylow subgroups of $J_{\mathcal F}$ are Sylow in $D$, and the matching never
needs to append an omitted term. This proves the restricted form as well. No
matching has to be found by the verifier.

\begin{example}
Take $D=S_3$, $a=2$ and $K=1$. The singleton contributes six.
The three flags ending at a subgroup of order two each contribute
minus two. This cancellation would fail if all four flags had unit
weight. For initial order two the three singleton flags each contribute
one. Decorating also by $X/K$ for $H=D$ and $X\ne\varnothing$ changes
this last sum from three to nine.
\end{example}

\subsection{Index counts}

Sum (1) over initial subgroups of order $a^j$. For $d=|D|$ all Sylow subgroups are conjugate, so the total is
\begin{equation*}
 A_{a,j}(D)=
 \begin{cases}
 d/a^j & j=\nu_a(d),\\
 0 & \text{otherwise}.
 \end{cases}                                                   \tag{2}
\end{equation*}
Here $\nu_a$ denotes prime valuation. Include an independent right $K$-orbit
in $X$ when $D=H$, writing $h=|H|$. On a positive instance we obtain
\begin{equation*}
 B_{a,j}(X)=[j=\nu_a(h)]\,(h/a^j)^2 .                           \tag{3}
\end{equation*}
Every flag contribution to (3) vanishes on a negative instance. Indeed the extra factor is $|X|/|K|$ independently of every continuation in (1).

For the matrix group criterion we prove the following precise
implementation statements in Sections~\ref{sec:pivots}--\ref{sec:normal}.
The counting assertions concern signed sums, including whenever a test
in the hypotheses of Theorem~\ref{thm:matrix} itself uses signs.

\begin{proposition}[Local counts]\label{prop:local}
Under the hypotheses of Theorem~\ref{thm:matrix} the following gaps
exist uniformly for $a\in\Pi$.
\begin{enumerate}
\item One can realize (2) for $D=H$ and (3) for $X$. The proof
gives a conjugation-invariant family of coded $a$-subgroups including
all Sylow subgroups and one indicator per code. For a given code
one may also attach an independent count of $X/K$.
\item For a coded $\ell$-subgroup $P$, $\ell>\max(n,2)$,
one can realize (2) for $D=N_H(P)/P$ for every inner prime $a$.
When $\ell=p$ one may first reject candidates failing a necessary
Sylow condition, giving zero for such candidates in the entire
construction.
\end{enumerate}
For a proof using only a membership test, part 1 holds at $a=p$ and
at primes bounded by the representation dimension.
\end{proposition}

Given (2) for every $a\in\Pi$ and $d\mid|G|$, a guessed divisor $v$ has a signed selector
\begin{equation*}
 \prod_{a\in\Pi} a^{\nu_a(v)} A_{a,\nu_a(v)}(D)=[v=d]\,v^t.     \tag{4}
\end{equation*}
Every valuation must match. On a match every factor equals $d$. Only the one-decoration count (2) is needed in (4).

\section{From the index counts to the decision bit}\label{sec:arith}

We now prove Theorem~\ref{thm:matrix} subject to
Proposition~\ref{prop:local}. The argument needs the value of an
auxiliary count on each surviving label. The number of witnesses
of either sign individually is immaterial.

\subsection{A normalizer index as an additional label}

Put $b_0=\max(n,2)$ and $\Lambda=\{\ell\in\Pi : \ell>b_0\}$. For $a\in\Pi$ let
$r_a=\nu_a(h)$ and $u_a=h/a^{r_a}$. For $\ell\in\Lambda$ and any Sylow $\ell$-subgroup
$P$ of $H$ set
\begin{equation*}
 v_\ell^*=[N_H(P):P],\qquad s_\ell=[H:N_H(P)].
\end{equation*}
These numbers are independent of the choice of $P$. Sylow's congruence gives
\begin{equation*}
 u_\ell=s_\ell v_\ell^*,\qquad s_\ell\equiv1\pmod\ell,\qquad
 \ell\nmid v_\ell^*.                                         \tag{5}
\end{equation*}

For a coded $\ell$-subgroup $P$ and a guessed divisor $v$ of $|G|$ prime to $\ell$, we require
\begin{equation*}
 [P\text{ Sylow in }H]\,[v=v_\ell^*]\,v^t .                    \tag{6}
\end{equation*}

To obtain (6), take $D=N_H(P)/P$ in (4) with part 2 of
Proposition~\ref{prop:local}. The normalizer condition used in
Lemma~\ref{lem:flag} gives $\ell\nmid |D|$ precisely when $P$
is Sylow in $H$. In that case $|D|=v_\ell^*$. Thus every nonsylow
candidate cancels or has been excluded. This test is a weighted
sum of signs. The computation does not branch on a guessed answer to
the question of maximality.

\subsection{One count per prime}

For $a\in\Pi$ use local labels and signed counts as follows.

\begin{itemize}
\item If $a\le b_0$ take label $j$ and count $F_a(j)=B_{a,j}(X)$.
\item If $\ell\in\Lambda$ take label $(j,v)$. Sum (6) over coded $P$ of order
$\ell^j$, including one independent $X/P$ decoration per candidate. Call the
result $F_\ell(j,v)$.
\end{itemize}

Allow $0\le j\le\nu_a(|G|)$ and, for the large primes, positive $v\mid |G|$
prime to the relevant prime. On negative instances every count is zero. On positive
instances each prime has exactly one label with nonzero signed sum. For small
primes the label and value are $r_a$ and $u_a^2$. For a large prime they are
$(r_\ell,v_\ell^*)$ and
\begin{equation*}
 s_\ell u_\ell (v_\ell^*)^t
 =u_\ell^2(v_\ell^*)^{t-1}
 \equiv(v_\ell^*)^{t+1}\pmod\ell .                            \tag{7}
\end{equation*}
The first factor $s_\ell$ counts Sylow subgroups, the second counts right orbits
in $X$, and the last comes from (4). The residue is a unit identifiable from
$v$ alone. This avoids taking $\ell-1$ independent witnesses at a large prime.

A global label $\lambda$ gives one local label for every prime. Put $d=\prod_a
a^{j_a}$ and $z_a=d/a^{j_a}$. Retain only labels with $v_\ell\mid z_\ell$ for
every large prime. The true label $\lambda_*$ satisfies these conditions by
(5). Define
\begin{equation*}
 S(\lambda)=\prod_a F_a(\lambda_a),\qquad
 m(\lambda)=\prod_a z_a^2 \prod_{\ell\in\Lambda} v_\ell^{t-1}
 =\left(d^2\prod_{\ell\in\Lambda}v_\ell\right)^{t-1}.
\end{equation*}
This last equality uses $\prod_a z_a=d^{t-1}$. On positive inputs $S(\lambda)$
vanishes away from $\lambda_*$ and $S(\lambda_*)=m(\lambda_*)$. Its surviving
value is known from the label. On negative inputs all sums vanish.

\subsection{Correcting the exact integer}

Set $E=1+(2+|\Lambda|)(t-1)$, $c=EL$ and $M=\prod_{a\in\Pi}a^c$. For every retained label,
\begin{equation*}
 m(\lambda)\mid d^E\mid M .
\end{equation*}
Indeed $v_\ell\mid d$ for every retained label, and $\nu_a(d)\le L$ since $d\mid
|G|$. Let $e_a$ be the least nonnegative Chinese remainder idempotent of the
component $a^c$ in $M$. Form the gaps
\begin{equation*}
 Z_a=\left(\sum_j F_a(j)\right)^{a-1}\quad(a\le b_0),
 \qquad
 Z_\ell=\sum_{j,v}\beta_\ell(v) F_\ell(j,v)\quad(\ell\in\Lambda),
\end{equation*}
where $\beta_\ell(v)$ is the least positive inverse of $v^{t+1}$ modulo $\ell$.
All $Z_a$ vanish on negative instances. On positive instances each is one modulo
its own prime by Fermat's theorem or (7). There is just one surviving local
label per prime, regardless of how many witnesses realize it.

Use the signed sum
\begin{equation*}
 B=\sum_a e_a\left(1-(1-Z_a)^c\right).
\end{equation*}
It vanishes on negative inputs and is congruent to one modulo $M$ on positive
inputs. To evaluate the corresponding \textbf{explicit integer} $B(\lambda)$
on a hypothetical label, replace each $Z_a$ in the formula by
\begin{equation*}
 z_a^{2(a-1)}\quad(a\le b_0),\qquad
 \beta_\ell(v_\ell) z_\ell^2 v_\ell^{t-1}\quad(\ell\in\Lambda).
\end{equation*}
At the true positive label these are the exact integer values of the gaps, so $B(\lambda_*)=B$ as integers.

On a guessed label compute $C(\lambda)=(1-B(\lambda))/m(\lambda)$ if this is
an integer and zero otherwise. The quotient involves only two explicitly calculated
integers. All witnesses on the same label receive the same coefficient, so cancellation
within a false label is preserved. At the true label divisibility holds. The
final signed sum is
\begin{equation*}
 \boxed{\displaystyle B+\sum_{\lambda} C(\lambda)S(\lambda)}.       \tag{8}
\end{equation*}
This is zero on negative instances. On positive instances it equals $B+1-B=1$.
Nothing in this argument divides an unknown gap or obtains an oracle answer
from a residue.

\subsection{Uniform size and witness accounting}

There are at most $L+1$ primes. Every nested flag has length at most $L$ in
the actual group, since a strict inclusion at least doubles order. The level
of normalizer orders uses (2) on the specified sections. It never constructs
further normalizer-order queries. Each $F$ therefore costs at most a polynomial
number of local certificates. The arithmetic above uses one chosen label per
summation branch and at most polynomially many independent copies in products.
The exponent $a-1$ on a signed count occurs only at $a\le b_0$. Powers of large
primes or field elements used \emph{as integers or field operations} use binary
powering. The exponents $c$ and $t$ are polynomially bounded and the intermediate
integers in $B(\lambda)$ have polynomial bit length. There is no enumeration
of a divisor lattice.

For clarity, on every term in the expansion of $B$ we may require at
least one factor $Z_a$ by using the binomial expansion with zero constant
term. Every nonzero summand then contains an attempted $X$-decoration,
as does every summand of the correction. Later we use this observation
for the tensor case, where the outer $X$ tests have unique transcripts.
It is unnecessary for the equality of the signed sums.

\begin{example}[The case of one prime]
Suppose $|G|$ is a power of two. Then $t=1$, $\Lambda=\varnothing$ and
$z_2=1$ on every label. Every proposed multiplicity $m$ is one. A
nonempty $X$ has $F_2(r_2)=1$, since $H$ is its own Sylow subgroup.
Thus the congruence step already gives the integer one. This boundary
case includes $|G|=1$, with $L=1$.
\end{example}

\begin{example}[Why the order label has to be local]
For $H=S_3$ embedded by permutation matrices in $\GL_3(5)$ let $X$
be a nonempty translate. At two the count (3) is nine, whereas at
three it is four. Neither factor represents a decision bit over the
integers. At five the correct Sylow subgroup is trivial, $v_5^*=6$
and the normalizer quotient is $H$ itself. The second order test at
five needs only (2) in this group. If it were to call the original
construction of the decision bit on the quotient instead, there would
be no decrease in group order to justify the recursion.
\end{example}

\section{Canonical codes for prime-power subgroups}\label{sec:pivots}

We next justify the local counts. The acting group throughout this section
is a subgroup of a product of general linear groups. The symbol $n$ can
be replaced by the total dimension of any faithful representation used
here. Only membership in the subgroup and, where relevant, in a
right-stable set of matrices will be used.

\begin{proposition}\label{prop:small}
Let $\ell=p$ or $\ell\le n$. For every $\ell$-subgroup $T$ there is a
unique verifiable code of polynomial length. It gives generators, an order
and a membership test. For an invertible block matrix $g$ one can select
a unique representative of $gT$. All operations other than tests in the
surrounding group or comparison set require only polynomial time and the
unique field transcripts of Section~\ref{sec:setup}.
\end{proposition}

The difficulty in nondefining characteristic is the choice of a common
ambient $\ell$-group in which to describe $T$. A free choice of
conjugating matrix would normally destroy the count. We first explain
how to describe subgroups once the ambient group is fixed. Then we
construct the ambient group intrinsically from the subgroup.

\subsection{A sequence of cyclic quotients}

Suppose $W=W_1>W_2>\cdots>W_{m+1}=1$ has homomorphisms
$d_i:W_i\to\F_\ell^+$ with kernel $W_{i+1}$ and fixed lifts $w_i$ of
one. Every element has unique coordinates
\[
                      w_1^{a_1}\cdots w_m^{a_m},
                      \qquad 0\le a_i<\ell .
\]
Read these by successive left division. If $z\in W_i$, then the first
$i-1$ coordinates of $gz$ equal those of $g$ and the $i$th increases
by $d_i(z)$. Indeed, after removal of the common prefix this is
additivity in $W_i$. No term $W_i$ need be normal in the full group.

For $T\le W$ call $i$ occupied if $T\cap W_i$ has nonzero image under
$d_i$. At each occupied $i$ take a row $t_i\in T\cap W_i$ with digit
one, normalized to have zero at every later occupied position. Such
rows exist by taking powers and right multiplying by powers of later
rows in increasing order. Two normalized rows for the same position
could first differ only at an unoccupied position. Left division would
give a subgroup element with this leading position, impossible. The
normalized rows generate $T$ by left division.

\begin{lemma}\label{lem:pivot}
The normalized rows can be checked without already knowing $T$. They
can be constructed in polynomial time from a list of generators in $W$
if the digit operations and membership in $W$ have polynomial cost and
$m$ is polynomially bounded.
\end{lemma}
\begin{proof}
Check the claimed digit pattern and membership in $W$. Require $t_i^\ell$
and $t_i^{-1}t_jt_i$ for every later row $j$ to sift into the later
list, by removing leading powers on the left and requiring identity
remainder. Descending induction shows that the later products form a
group normalized by $t_i$, since inclusion suffices for conjugates of
a finite subgroup. The next row enlarges that group by exactly $\ell$
as its image in $W_i/W_{i+1}$ is a generator. Unique ordered products
follow. In particular the occupied positions are exactly those claimed,
and the group order is $\ell$ to their number.

For construction, start with no rows, sift the supplied generators
and insert a normalized row when a nonzero remainder has a missing
leading position. Repeat also with the power and conjugation tests.
Clean later pivot digits of earlier rows after insertion. The cleaned
and original lists generate the same group since cleaning uses later
rows. Each failure adds a pivot, and each added row belongs to the
group generated by the input. At termination the verified group
contains all the supplied generators and is contained in their group.
Every operation with an exponent uses binary powering.
\end{proof}

Similarly clear the digits of $g\in W$ at the occupied positions by
\emph{right} multiplication. The output is unique in $gT$ by the
first-difference argument. If $g$ lies outside $W$ but a canonical
representative $r_0$ of $gW$ is available, put $g=r_0w$, clear $w$
to $w'$ and return $r_0w'$. Here $W$ may act over an extension field.
Whenever $g$ and $T$ are rational over $k$, the final output belongs
to $gT$ and hence is rational, even when $r_0$ is not.

\subsection{Defining characteristic}

In defining characteristic $p$ use the following intrinsic filtration on each
named space for the candidate $p$-group $T$. Start from zero, take the full
common fixed space on the quotient and repeat. Every nonzero quotient has a
nonzero fixed vector since orbit counting makes the number of fixed vectors
divisible by $p$ and zero is fixed. Extend the basis at each step by the first
independent rows of the echelon basis for the new space. In the resulting coordinates
$T$ lies in a product $W$ of full upper unitriangular groups. For verification,
guess the adapted bases, verify the pivot list in $W$ by Lemma~\ref{lem:pivot}
and recompute every space and basis from the resulting rational generators.
Require exact equality. Strict upper positions in order of increasing distance
from the diagonal, with fixed tie order and prime-field coordinates within each
entry, give the digit chain. Once earlier entries vanish, multiplication adds
the current coordinates since cross terms use shorter distances. Elementary
shears give the lifts. Nonzero digits are normalized by inversion in the prime
field and binary powers, even for large $p$.

For a comparison $g$, express columns in the adapted source basis. Right multiplication
by $W$ adds arbitrary earlier columns to each column. Reduce each successively
to vanish on the first independent set of rows of the earlier column matrix
within the same named block. These rows depend only on the earlier column space.
Restriction to them is an isomorphism on that space, so each reduced column
is unique in its coset. This gives the representative of $gW$ used below. This
construction uses no orbit of size $p$.

For clarity, a basis of a subspace represented by echelon rows is
transposed to give basis columns in a change-of-basis matrix. A block
diagonal candidate for $g$ is written in the adapted source basis with
unchanged target coordinates. The normalized columns give $r_0$ in
these same coordinates. A reduction to zero at the subgroup pivots
now gives the required representative. The defining-characteristic subgroup code contains only
the adapted bases and pivot rows, and every row is in the original field.

\subsection{A splitting field for the other small primes}

Now suppose $\ell\ne p$ and $\ell\le n$. Set $a=\max_{1\le i\le n}\nu_\ell(q^i-1)$.
If $a=0$ only the trivial subgroup occurs, given the empty code, and each comparison
is its own representative. Otherwise use the construction of Section~\ref{sec:setup}
to get a splitting field $L$ (local notation) of degree at most $n$, and the
generator of the scalar group $C$ of order $\ell^a$. A rational $\ell$-element
has all its eigenvalues in $L$, since each is of prime-power order with degree
at most $n$. All these elements are semisimple. For the induced actions on invariant
subspaces, the same spectral assertion holds since the eigenvalues are drawn
from the original representation.

\subsection{A rotation system determined by the subgroup}

Let $T$ be an $\ell$-subgroup. For each named space compute the span $A$ of
$T$ over $L$ by multiplication closure. Its absolute isotypic projectors are
defined over $L$. Indeed over the closure the group algebra image is a product
of full matrix algebras by Maschke's theorem and the simple-algebra decomposition~\cite{CR}.
Use the trace on one simple constituent, never the trace multiplied by its multiplicity
on the space. Distinct simple constituents have different trace functions, since
a matrix unit in one factor distinguishes their traces on the span. All traces
belong to $L$, so Frobenius over $L$ fixes each type and its central projector.
Split the center as in Section~\ref{sec:setup}. Use deterministic choices throughout,
ordering normalized subspaces or operators by their coordinate encodings.

Starting at one isotypic space, suppose a parent space carries an isotypic action
of its stabilizer $J$ with simple dimension $b>1$. The projective image on the
simple module is a nontrivial $\ell$-group. A central element of order $\ell$
there lifts to a nonscalar group operator with scalar $\ell$th power. Conjugation
acts on its line through $\ell$th roots of unity, nontrivially by irreducibility.
Compute all such eigenlines in the \textbf{span algebra} on the parent by intersecting
successively with the $\ell$ possible conjugation eigenspaces for each generator.
At every stage the sum of the spaces is direct, so the number retained is at
most the algebra dimension. At completion every nonzero joint space is a line.
On the simple factor a nonzero intertwiner with a character twist is invertible
and unique up to scalar, and the algebra acts identically on the multiplicities.

Choose the first nonscalar line whose normalized operator splits over $L$. Its
$\ell$th power is scalar by commutation, and the lift above guarantees existence.
Factor only the degree-$\ell$ polynomial for that power. There are $\ell$ distinct
eigenspaces permuted transitively, with cyclic order given by multiplying the
eigenvalues by the fixed primitive $\ell$th root. The parent stabilizer acts
on these children by cyclic rotations. A child stabilizer acts on its child
with simple dimension $b/\ell$ and unchanged multiplicity. Indeed a proper nonzero
invariant subspace of the simple eigenspace would yield a proper invariant subspace
of the original simple module by taking the direct sum over its translates.

Use echelon codes in the fixed ambient coordinates for spaces. Normalize operators
in the corresponding echelon bases by their first nonzero entry and order the
resulting strings lexicographically. Choose the first parent in a transitive
level. Transport its ordered children to every other parent by $T$, normalizing
the transported list by the least cyclic rotation, including at the first parent.
This is independent of transport since any ambiguity is a rotation. The next
level is transitive. The isotypic roots are ordered by the echelon codes of
their spaces. Once the root order and cyclic child lists are fixed, paths from
the roots determine all node indices. Continue until the leaf stabilizers act
by scalars. Each tree level and its cyclic orders depend only on $T$ and the
supplied ambient coordinates. They do not depend on the generating list used
to compute it.

At the first leaf in each tree take an echelon basis. Transport to each leaf
by $T$ and normalize the entire ordered basis there by dividing by the $\ell$-primary
part of the first nonzero entry of its coordinate list. This part is obtained
by an exponent one modulo $\ell^a$ and zero modulo $(|L|-1)/\ell^a$. Ambiguity
in transport is one scalar in $C$ on the whole leaf. The normalized basis is
therefore unique. Between corresponding bases every element of $T$ acts by a
single scalar in $C$ per leaf and the indicated tree rotations.

This puts $T$ inside a canonical group $W$ over $L$. It allows independent rotations
at every internal node and independent scalars in $C$ at the leaves, acting
on the ordered bases without permuting the basis positions within a leaf. Separate
trees do not exchange roots. The group $W$ need not consist of rational matrices.

\subsection{Canonical verification and right coset selection}

The witness supplies the trees, bases and a pivot list for a subgroup of $W$.
Check direct sums, orders, dimensions and rationality of the proposed subgroup
generators. Require full regular rooted trees with $\ell$ children at each internal
node and equal leaf dimensions within a tree. Read node rotations parent before
child, followed by low digits of the leaf scalar exponents, using fixed traversal
and ordering conventions. On the subgroup with all earlier digits zero each
digit is a homomorphism to $\mathbb F_\ell^+$. A scalar with its first $i$ digits
zero reveals the next digit by raising to $\ell^{a-i-1}$ and comparing the $\ell$
possible values. Digit lifts are immediate from the tree and powers of the chosen
generator. The number of levels is polynomial.

Two details about this construction are useful. First, the nonscalar
line test is intrinsic even if the generator list is changed. Intersecting
with the conjugation eigenspaces of all generators gives exactly the
simultaneous eigenvectors for all group elements with characters taking
values in $\mu_\ell$. Distinct characters on a generating set differ at
one of its members. The line exists because a representative of a central
projective element of order $\ell$ is carried by conjugation to scalar
multiples of itself, and its $\ell$th power is scalar. If the conjugation
character were trivial, Schur's lemma (compare~\cite{Serre,CR}) would force that representative to
be scalar. Its eigenvalues in the original representation lie in $L$.
Any conjugation line found by the same procedure gives an intertwiner
of the simple constituent with a twist. Its $\ell$th power is a nonzero
scalar. The requirement that it split in $L$ is imposed before ordering
the eligible lines. This explains why the algorithm always descends to
smaller simple dimensions. In particular, the same argument over an
algebraic closure gives dimension at least $\ell$ for any nonlinear
simple constituent, irrespective of the size of the prime.

Second, in this description the sequence of cyclic quotients can be
read from the action on the ordered tree. When the earlier rotations
are zero, every ancestor of the current node is fixed with all children
in their assigned positions. The rotations on its children add modulo
$\ell$ on this subgroup. After all rotations vanish, one reads the scalar
coordinates in a direct product of cyclic groups. A cyclic generator
has already been fixed without a choice of discrete logarithms. The
integer $\ell^a$ is the full $\ell$-part of $|L^\times|$, since the
extension degree is at most $n$ and the construction includes a root of
that order. The factor of an entry in the complementary subgroup is
unchanged by multiplying the entry by an $\ell$-primary scalar. This
is why normalization of the entire ordered tuple is unambiguous.

Apply Lemma~\ref{lem:pivot} to the proposed rows, checking membership
in $W$ first by testing the images of the leaf bases for scalar agreement,
orders and the allowed rotations. A full level of a tree contains at
most $n$ nodes and each internal node has at least two children. Thus
the number of nodes and the size of a list of scalar digits are
polynomially bounded.
Recompute the trees and bases from this subgroup and check equality. This is
polynomial because the guessed and verified ambient digit chain is already available.
To get generators of a parent stabilizer traverse the orbit of the parent. If
$B$ is the chosen parent, let $u_D$ carry $B$ to each orbit member $D$, with
$u_B=1$. For each generator or inverse $t$ use the edge difference $u_{tD}^{-1}
t u_D$. These matrices fix $B$. Along any word in the generators that returns
$B$ to itself, the intermediate transporters cancel, proving generation. Compress
in $W$ after every step. Reject proposed generators not actually in $W$. Cap
each node orbit at the number of leaves of that tree, checking all generator
images. Cap the number of orbit steps by twice the dimension times the current
generator list size, including inverse edges. Valid node sets are transitive
within their level, so these bounds do not discard genuine codes. Thus computing
the canonical trees in verification does not presume a prior polynomial-size
vector orbit. The intrinsic construction proves there is exactly one accepted
code per subgroup. Require membership in $H$ on its generators.

For $g\in X$ first canonically represent $gW$ over $L$. Express the input columns
in the adapted leaf bases, with original coordinates on the output side. Normalize
each leaf tuple by the primary part of its first nonzero entry. Minimize the
tuple sequence under tree rotations. This can be done from the bottom up, minimizing
the children first and then choosing the least rotation of their tuple sequences.
The result is an actual matrix $r_0\in gW$. In defining characteristic use instead
the adapted upper unitriangular overgroup and ordinary echelon column reduction.

To justify this last minimization, once a rotation at a parent is
fixed, the allowed choices in its subtrees are independent. Replacing
any child sequence by a smaller sequence in its own orbit lowers the
concatenation in that fixed order. It therefore suffices to minimize
each child and then try only the $\ell$ cyclic rotations. The full
ordered tuple is expressed as a matrix in the fixed leaf basis and
then returned to the original coordinates. The construction selects
$r_0$, so the previous pivot rule selects $gT$. This completes the
proof of Proposition~\ref{prop:small}.

\paragraph{Using the codes.}
To verify $T\le H$ test the generators. For an inclusion $T\le T'$
sift the generators in the coordinates of $T'$, first testing the
ambient group conditions. This is well-defined in rational coordinates
even if the two ambient groups use different bases. Test strictness by
orders. For a flag require all earlier terms to be normalized by the
final generators. Test $g\in J_{\mathcal F}$ by membership in $H$ and
sifting conjugated generators at each term. Require $g$ to be its own
selected representative modulo the initial subgroup. The resulting
count is $|J_{\mathcal F}|/|T_0|$. An independent element of $X$
subject to the same representative rule realizes the extra factor of
(3). This proves the membership-only assertion of
Proposition~\ref{prop:local}.

\section{Large primes outside the characteristic}\label{sec:large}

The $\ell$ choices at each node in the preceding proof are affordable
only for small $\ell$. For $\ell>n$ with $\ell\ne p$, we have instead
the strong conclusion of that proof that every simple constituent has
dimension one over an algebraic closure. Thus every $\ell$-subgroup
is abelian and spans a commutative reduced algebra. This section
requires only the available bits in \eqref{eq:sections} and membership.

\subsection{Computing spans by smaller algebras}

\begin{lemma}\label{lem:span}
From the first test in \eqref{eq:sections}, the spans of the full
intersection and of its primary parts are available, also with a
specified coefficient subalgebra.
\end{lemma}
\begin{proof}
Let $K=H\cap A^\times$. One can recover the span of $K$, or the span of its
unique $a$-primary subgroup $K_a$ for any prime $a$, using only the first quantity
in \eqref{eq:sections}. More generally, for $A_0\subseteq A$ a given unital
subalgebra one can recover $A_0[K_a]$. To do this guess a unital subalgebra
$C$ between $A_0$ and $A$. Require that the $a$-parts of $|H\cap C^\times|$
and $|K|$ agree. This exactly says $K_a\le C^\times$. Require failure of this
equality on every maximal proper subalgebra of $C$ containing $A_0$. These tests
characterize $C=A_0[K_a]$ uniquely. For the whole group use the same test with
full orders and take $A_0=kI$.

The maximal proper subalgebras have a polynomial list. For a product of fields,
shrink one factor to a maximal proper subfield or identify two isomorphic factors
by one of their field isomorphisms. Indeed a projection with proper image gives
the first containment. With all projections surjective, the putative subalgebra
is itself a product of fields and each projection factors through one of them
by an isomorphism. Unless all factors are independent two projections use the
same factor. This gives the second containment. The stated operations are maximal
by the same description. Subfields use Frobenius fixed spaces. To obtain an
isomorphism of equal-degree fields split their tensor product over $k$ and take
either inclusion into one ordered field component, inverting one inclusion.
All the others follow by Frobenius. An algebra basis has polynomial encoding,
and guessing the unique correct answer with signed tests gives each output bit.

For the relative span retain from the maximal-subalgebra list only
those containing $A_0$. If $A_0[K_a]$ is proper in $C$, some maximal
proper subalgebra of $C$ contains it. This confirms the relative
criterion. Every field factor in this list has degree at most the
dimension of the original algebra, and the tests are uniform.
\end{proof}

\subsection{Coding a restricted family}

Guess the echelon basis of a commutative reduced unital $k$-subalgebra
$A\subset R$. Test closure, commutativity and the identity by linear
equations and products. Injectivity of $q$th powering tests reducedness, since
a nilpotent element would be killed by some iterate, whereas in a product
of finite fields powering is bijective. Put
\[
                    K=H\cap A^\times,\qquad T=K_\ell .
\]
Require $A=k[T]$ by Lemma~\ref{lem:span}. The order of $T$ is
the $\ell$-part of the available integer $|K|$. For a Sylow subgroup
$P$ choose $A=k[P]$. Then $P\subseteq K_\ell$ and maximality makes this
equality. Thus the family contains all required Sylow subgroups. It
is conjugation-invariant and the correspondence between accepted
algebras and represented groups is one-to-one. More explicitly, its
image consists of groups $T$ with
$T=(H\cap k[T]^\times)_\ell$. The subgroup of order one is treated
by the same test. It need not be accepted when it is not Sylow.

\subsection{Counting orbits by linear subspaces}

For each code count $X/K$ by guessing the echelon basis of a subspace $U$ of
the full block matrix space of the same dimension as $A$. The intended subspace
is $gA$. For each primitive field idempotent $e$ of $A$ take the first basis
element $u_e$ with $u_e e\ne0$, rejecting on failure. Put $r_0=\sum_e u_e e$.
For a genuine $gA$ this is invertible since $g^{-1}r_0$ has nonzero residue
in every factor. Check invertibility and $U=r_0A$. Finally test $X\cap r_0 A^\times$
by the last test of \eqref{eq:sections}. This is nonempty precisely for the
desired codes. For $g,g'\in X$, equality $gA=g'A$ holds precisely when $g^{-1}g'\in
K$, by applying the equality to the identity and using inverse closure. Thus
there is one code per right $K$-orbit. Multiply by $|K|/|T|$ using a single
binary integer below this bound. This gives the required $|X|/|T|$ count.

For the normalizer decoration the key identity is
\begin{equation*}
N_H(T)=\{h\in H:hAh^{-1}=A\}.
\end{equation*}
One direction uses $A=k[T]$. Conversely normalizing $A$ inside $H$ normalizes
$K$ and hence its characteristic $\ell$-part $T$. In particular $K\le N_H(T)$.
Run the subspace test with $H$ in place of $X$ and also require $r_0 A r_0^{-1}=A$.
This test does not depend on the chosen invertible representative since units
of $A$ normalize it. Multiply again by $|K|/|T|$. This realizes $|N_H(T)|/|T|$
exactly even when the normalizer is nonsolvable.

\subsection{Joint normalizers for flags}

For a strict flag $T_0<\cdots<T_b$ let $A_i=k[T_i]$, $K_0=H\cap A_0^\times$
and $T=T_0$. Inclusion between coded groups is equivalent to inclusion between
the corresponding algebras. In the reverse direction use inclusion of the intersections
of their unit groups with $H$, then take the unique $\ell$-parts. Strictness
follows from the bijection. Every term is abelian and the restriction to $N_H(T)$
is automatic. Since $A_b$ is commutative, $K_0$ centralizes every $A_i$ and
lies in $J_{\mathcal F}$. Use the code $U=h A_0$ as above with $H$ in place
of $X$. For its invertible reference $r_0$ require all equations
\begin{equation*}
r_0 A_i r_0^{-1}=A_i .
\end{equation*}
These are unchanged by right multiplication by $A_0^\times$. The normalizer
identity at each term proves that the counted subspaces correspond exactly to
$J_{\mathcal F}/K_0$. Multiply by $|K_0|/|T|$. Neither quotient notation here
requires a normal subgroup.

The corresponding flag of algebras and the subspace
$gA_0$ use a total of polynomially many field entries even when the
subgroups have exponentially large orders. The restricted family
satisfies the hypotheses following Lemma~\ref{lem:flag}, so the counts
for (2) and (3) follow with the indicated multiplicities. Together
with Proposition~\ref{prop:small} this proves part 1 of
Proposition~\ref{prop:local}.

\section{Section tests on the associated graded space}\label{sec:grade}

A large prime may be the field characteristic. Its subgroups then
have pivot codes, but we also need to work in a quotient by a unipotent
kernel. We prove a more general statement about the image attached to
a flag. Only the two tests involving $H$ in \eqref{eq:sections} are
needed in this section.

Fix a flag on each named space, a splitting, the group $B$ preserving the flags,
and its projection $\pi$ to the graded product of general linear groups. Write
$U=1+J$ for its block unitriangular kernel, $J$ the strictly flag-raising algebra.
Set
\begin{equation*}
 K=H\cap U,\qquad Q=\pi(H\cap B).
\end{equation*}
We prove that membership and the order and translate tests of \eqref{eq:sections}
for $H$ give membership and the corresponding subgroup tests for $Q$. This also
works for the zero-length filtration with $U=1$.

\begin{proposition}\label{prop:graded}
Given membership and the two section tests for $H$ as available bits,
the code of $K$ and membership in $Q$ are available, as are
\[
                  |Q\cap A^\times|,\qquad
                  [Q\cap a A^\times\ne\varnothing]
\]
for each graded block algebra $A$ of the type in Theorem~\ref{thm:matrix}
and each invertible graded block matrix $a$.
\end{proposition}

\subsection{Unitriangular operations}

Use coordinates adapted to the flags, with the diagonal blocks
representing their graded quotients. Order allowed strict upper entries
by increasing distance from the diagonal, omitting all entries inside
the diagonal blocks, and use prime-field coordinates within an entry.
The argument of Lemma~\ref{lem:pivot} gives a canonical code for
every subgroup of $U$ in this \emph{fixed} system of coordinates.

Obtain the canonical code of $K$ by signed summation over chains of subgroups
inside $K$ with sign by length, testing the pivots by membership. Filter on
the first term's code. Appending or deleting $K$ proves that every bit is available.
Membership of $a$ in $Q$ follows by testing $H\cap \widehat a U$, where hats
indicate block diagonal lifts. Guess $h$ in the intersection and require $\widehat
a^{-1}h$ to be reduced in its right $K$-coset. There is one surviving representative
exactly when a lift exists.

We need one further elementary operation. For supplied subgroups $K,C$ of $U$,
canonically reduce $u$ modulo $K u C$. Act by $(k,c):u\mapsto kuc^{-1}$. In
the minimization use the raw matrix-entry digits of $u$, read in the order above.
The pivot codes of the acting groups use the quotient coordinates of Lemma~\ref{lem:pivot}.
The two systems agree at the first nonzero digit. At a current matrix fix the
group preserving its earlier entry digits. Its displacement on the next digit
is additive because left and right unitriangular multiplication preserves the
first nonzero digit of a difference. More explicitly, if $u$ and $u'$ agree
before the current digit, then $k(u-u')c^{-1}$ has the same current digit as
$u-u'$, since cross terms from shorter distances vanish. Apply this fact to
the displacement of one acting element before applying a second one. If this
homomorphism is nonzero, any nonzero generator image allows one to set the digit
to zero. Otherwise retain its forced value. Continue with the kernel. To obtain
the kernel starting from an ordered pivot list use the last row with nonzero
image, clear earlier images by right multiplication by powers of that row and
delete it. Distinct surviving leading positions give distinct products, and
their number equals the kernel order. The new generators may be put back into
canonical pivot form before the next step. Since the acting group preserves
the filtration on differences, the prefix stabilizer acts transitively on the
orbit elements with the chosen prefix. This proves by induction that the result
is the unique lexicographic minimum, even for a large binary prime. The argument
applies to the product of two unitriangular groups by using separate blocks.

\subsection{A family with a unique maximum}

Fix a graded unital commutative reduced algebra $A$ and identify $T=A^\times$
with its block diagonal lift. Write $S=Q\cap T$. For $u\in U$ define
\begin{equation*}
 S_u=\{t\in T:utu^{-1}\in H\},\qquad C_u=C_U(S_u).
\end{equation*}
We can determine $|S_u|$ and $k[S_u]$ by Lemma~\ref{lem:span} on the conjugate
algebra $uAu^{-1}$ and conjugating back. The centralizer $C_u$ is one plus the
space of elements of $J$ commuting with that span. For generators refine the
intersections with the powers of $J$ into prime-field steps and use one plus
each basis lift. Each step modulo deeper terms is additive, so successive cancellation
proves generation.

The two crucial properties are
\begin{equation*}
 \text{some }S_u=S,\qquad
 S_u\le S_v\quad\Longleftrightarrow\quad v\in K u C_u .
 \tag{9}
\end{equation*}
For the first, take a complement to $K$ in the inverse image of $S$ inside $H\cap
B$. More precisely $K$ is a normal Sylow $p$-subgroup there and $S$ has order
prime to $p$. The complement is conjugate by $U$ to $S$ in $U\rtimes S$. For
the second, the two lifts of $S_u$ given by $u,v$ are complements to $K$ in
its inverse image whenever $S_u\le S_v$. They are conjugate by $K$. Since conjugation
by $K$ does not change their projections and each lift projects bijectively,
the conjugacy is pointwise over $S_u$. Hence $v=kuc$ for some $k\in K,c\in C_u$.
The converse is direct.

Here is a proof of the special case of Schur--Zassenhaus used in (9)~\cite{Isaacs}.
For a finite group with normal $p$-subgroup $P$ and quotient $D$ of order prime
to $p$, induct on $|P|$. For $P\ne1$ choose the characteristic elementary abelian
subgroup $E$ of elements of order dividing $p$ in the center of $P$. First split
modulo $E$ and pass to the inverse image of the complement. For an extension
of $D$ by $E$ choose a section with additive factor set $f(g,h)$. The section
induces the $D$-action on $E$. The associative law gives
\begin{equation*}
 f(g,h)+f(gh,t)=g f(h,t)+f(g,ht).
\end{equation*}
Averaging in $t$ gives $f(g,h)=b(g)+g b(h)-b(gh)$ with $b(g)$ the average of
$f(g,t)$. Subtracting $b$ from the section splits the extension. For conjugacy,
first align the two complements modulo $E$ by induction. Within their common
inverse image the difference of the two sections is a crossed homomorphism $d(gh)=d(g)+g
d(h)$. Averaging gives $d(g)=w-gw$, so conjugation by an element of $E$ aligns
them.

Retain exactly the $u$ equal to the canonical minimum of $K u C_u$. Equality
of $S_u,S_v$ gives the same centralizer and the same double orbit. Consequently
there is at most one retained $u$ per subgroup. One must not assume that every
smaller $S_u$ has a retained representative, since reducing $u$ may enlarge
the subgroup. But if $S_u=S$, (9) forces every member of its double orbit to
give $S$ as well. Hence the retained family ordered by (9) has a unique maximum,
with a unique code $u_*$. Strict inclusion is decided by (9) and the orders.
In particular testing inclusion does not require generators of $S_u$.

Sum over nonempty strict chains of retained codes with sign by number of strict
inclusions. Appending or deleting the maximum cancels all chains except its
singleton. Filtering on a bit of the first code gives that bit of $u_*$. This
provides $|Q\cap T|=|S_{u_*}|$ and its span, with polynomial branch size because
a strict inclusion at least doubles the subgroup order.

\subsection{Translates}

Put $T_* = u_* T u_*^{-1}$. To decide $Q\cap aT\ne\varnothing$, guess $r\in
B$ with $\pi r=a$ and test $H\cap rT_*\ne\varnothing$ by \eqref{eq:sections}.
These $r$, if present, constitute precisely one \textbf{left} $K$-orbit. Indeed
if $h\in H\cap B$ has $\pi h=a t$, take $r=h u_* t^{-1}u_*^{-1}$. Conversely
any valid $r$ gives such an $h$. If $h,h'$ work, the ratio $(\pi h)^{-1}\pi
h'$ belongs to $S$ and has its lift in $H\cap T_*$. Therefore $h'=k h c$ with
$k\in K,c\in H\cap T_*$. Removing their unique right factors to project to $a$
gives $r'=k r$. Require $r\widehat a^{-1}$ to be reduced for left multiplication
by $K$. The single surviving representative gives the exact answer bit.

This proof uses only the original subgroup tests, the order tests in \eqref{eq:sections}
and a bounded nesting of signed filters. In particular it handles an arbitrary
unipotent extension without imposing equations on its successive action on the
comparison data.

\paragraph{Why the two chain sums have unit mass.}
In both uses of a maximum, take \emph{all} nonempty chains in the
specified finite poset. On a chain ending below the maximum, append
it. On a nonsingleton chain ending at the maximum, delete it.
Both moves preserve the first element. The remaining singleton
has sign one. Filtering by an initial bit therefore costs no unknown
factor. No quotient by conjugacy is taken in either poset. On the
subgroups of $K$ all pivot lists are relative to the same prescribed
upper triangular group, so testing an inclusion by sifting suffices.
In (9) testing membership in the double orbit can be done by reducing
both arguments using the \emph{same} $K,C_u$. The order test then
distinguishes equality and strict inclusion. Since the length is bounded
by the bit length of $|G|$, all chains are affordable on one branch.
The reduction for left multiplication in the translate test can equally
be obtained by inverting, reducing for right multiplication and
inverting back. This completes Proposition~\ref{prop:graded}.

\section{Orders inside a normalizer}\label{sec:normal}

We prove part 2 of Proposition~\ref{prop:local}. There are two primes
involved. The \emph{outer} prime $\ell>\max(n,2)$ determines the
candidate $P$. For each \emph{inner} prime $s\in\Pi$, with
$D=N_H(P)/P$, we must realize the signed count
\[
                       [j=\nu_s(|D|)]\,|D|/s^j.
\]
Only this count with one normalizer decoration will be required. In
particular we never need to test a translate of a hidden coset in
$D$ other than the subgroup tests used for (2).

\subsection{The outer prime is the characteristic}

On each named space $V$ take the intrinsic flag
\begin{equation*}
 F_0=0,\qquad F_{i+1}/F_i=(V/F_i)^P
\end{equation*}
until the whole space is reached. Every nonzero quotient has a nonzero fixed
vector by orbit counting. Compute by fixed-space equations of generators and
choose echelon splittings. Let $B\le G$ preserve the flags, $U$ be the kernel
of its action on successive quotients and $\pi:B\to G_{\rm gr}$ the graded projection.
Then $U$ is a $p$-group, $P\le H\cap U$, and every element normalizing $P$ preserves
the flags.

Test $H\cap U=P$ by Proposition~\ref{prop:graded} and the pivot order test. Failure excludes every Sylow candidate. On success,
\begin{equation*}
 N_H(P)=H\cap B,\qquad Q=\pi(H\cap B)\simeq N_H(P)/P.
\end{equation*}
Indeed $H\cap B$ normalizes its kernel $P$. The opposite inclusion follows from
the intrinsic flag. Thus it suffices to lift under the original subgroup predicate.
The extra condition $p\nmid |Q|$ is essential. Together these tests characterize
Sylow subgroups. A proper subgroup of a finite $p$-group is strictly contained
in its normalizer in that group, while the quotient by a normal Sylow subgroup
has order prime to $p$.

On success use part 1 of Proposition~\ref{prop:local} on $Q$, with
the two section tests supplied by Proposition~\ref{prop:graded}. The
ambient graded product still has total dimension $n$. The prime $s$
may itself equal $p$ since the membership procedure for pivot codes
works without any bound on $p$. We use no extra $X$-orbit in this
inner count.

\subsection{The outer prime is different from the characteristic}

Write $A=k[P]$, $J=N_H(P)$ and $D_0=H\cap A^\times$. Then $J$
is the normalizer of $A$ in $H$ and $P\le D_0\trianglelefteq J$.
The integer $|D_0|$ is available. We must handle $|J/P|$ even
though $P$ may have been supplied only through its algebra.

\subsection{Projective action for $s\le n$ or $s=p$}

Let $M=\operatorname{End}_A(V)$. In a field decomposition of $A$ this is a product
of full endomorphism algebras over the individual fields. Its commutant over
$k$ is precisely $A$, by commuting first with the field scalars and then with
matrix units. Thus the conjugation action of $J$ on $M$ realizes $J/D_0$ faithfully
on a space of dimension at most $n^2$.

Membership in this image is available as a bit under the original section hypotheses. For a proposed invertible map $\phi$ on $M$, solve
\begin{equation*}
r_0 m=\phi(m)r_0\qquad(m\text{ in a basis of }M)
\end{equation*}
over $k$, subject to preserving the named spaces. Require an invertible solution.
The following rank-increase procedure suffices even on invalid guesses, since
only successful outputs need be verified. If a genuine lift exists it identifies
the two semisimple modules. The named-space projections are in $M$ and must
be fixed by $\phi$. Check this. Starting with the zero solution, find an equivariant
projection onto its kernel and on the target an equivariant projection onto
a complement to its image, by linear equations. At each singular stage some
basis solution sandwiched between these projections is nonzero. Indeed kernel
and cokernel are isomorphic by cancellation of the common image summand, and
one may extend an isomorphism between these pieces by zero. Add the sandwiched
solution to increase rank. Reject on any failure, and verify the final equations
and invertibility.

Every invertible solution belongs to $r_0 A^\times$ by the commutant identity.
Check $r_0 A r_0^{-1}=A$ and test $H\cap r_0 A^\times\ne\varnothing$ by \eqref{eq:sections}.
These conditions are sufficient and necessary since $A^\times$ centralizes the
outer algebra $A$. The membership test never selects a lift from a large field
coset.

Apply the small-prime canonical subgroup and normalizer predicates to $J/D_0$
with this membership test. Use normal flags and formula (2). The defining prime
procedure works irrespective of prime size. Otherwise $\dim_k M\ge n$ since
a summand of multiplicity $c$ over a field of degree $e$ contributes $ec^2\ge
ec$ dimensions. Thus the small-prime procedures apply.

Use the stratum $j-\nu_s(|D_0|)$, treating negative indices as zero. Multiply
its count by the explicit integer $|D_0|_{s'}/|P|$, where a subscript $s'$ denotes
the factor prime to $s$. This is integral since $s\ne\ell$. The product gives
the stated count for $J/P$.

\subsection{Combined field algebras for $s>n$, $s\ne p$}

Do this calculation in $J$ itself. Every $s$-subgroup of $J$ centralizes $A$.
Indeed conjugation permutes the primitive geometric idempotents of $A$, at most
$n$ in number, and $s$ exceeds this degree. Since the idempotents span the split
algebra, the action on $A$ is trivial. An $s$-subgroup $U$ is abelian as before,
so $A[U]$ is commutative reduced by simultaneous diagonalization.

Use commutative reduced algebra codes $B\supseteq A$. For each such $B$ put
$K_B=H\cap B^\times$. It lies in $J$ since it centralizes $A$. Require
\begin{equation*}
B=A[U_B],\qquad U_B=(K_B)_s .
\end{equation*}
Here $(K_B)_s$ denotes the unique $s$-part. This check is the relative span test of Lemma~\ref{lem:span}, using $A$ as coefficient subalgebra.

All Sylow $s$-subgroups of $J$ are represented by taking $B=A[U]$ and using
maximality. Inclusions are again equivalent to algebra inclusions. Within $J$,
normalizing $U_B$ is equivalent to normalizing $B$ since $J$ normalizes $A$.
Use the large-prime flag proof of Section~\ref{sec:large} in $J$ with the new
codes. For an inner flag $B_0<\cdots<B_f$ use a subspace $gB_0$ and the section
test in $H$. Require its invertible reference to normalize all $B_i$ and $A$.
This counts the inner joint normalizer modulo $K_{B_0}$ exactly, because $B_0^\times$
centralizes $A$ and every $B_i$.

If $s\ne\ell$, the initial inner stratum is $j$ and the extra multiplicity per orbit is
\begin{equation*}
\frac{|K_{B_0}|}{|U_{B_0}|\,|P|}.
\end{equation*}
It is an integer since $K_{B_0}$ contains both groups of coprime orders. The
resulting signed count is the $s$-free part of $|J|$ divided by $|P|$ on the
correct stratum and zero elsewhere. If $s=\ell$, use inner stratum $j+\nu_\ell(|P|)$
and multiplicity $|K_{B_0}|/|U_{B_0}|$. Removing the $\ell$-part of $|J|$ already
removes $|P|$. This proves the normalizer theorem, including $s=\ell$. At no
stage does the construction divide a signed count.

\subsection{Closing the count}

These procedures establish part 2 of Proposition~\ref{prop:local}.
All the normalizers used in part 1 are handled by tests on a matrix
or a translate, without another quotient calculation. The outer quotient
test in part 2 uses only the already proved part 1 or its explicitly
modified multiplicity. It calls the section tests on the original group
or on the graded image. The latter tests in turn use only operations in
a unitriangular kernel and the given tests on the original group.
This order of dependence bounds the nesting of Lemma~\ref{lem:bits}.
Dimensions of all spaces in this proof are polynomial in $n$. In
particular the conjugation representation has dimension at most $n^2$.
Orders of actual subgroup chains are bounded by $|G|$, while even a
proposed chain inside $\GL_{n^2}(q)$ uses at most a polynomial number of
strict inclusions. Every list or transcript of variable length is
padded canonically. Tests of a generated subgroup use its generators
only after the code, its ambient representation and its dimensions
have been checked.

Thus Proposition~\ref{prop:local} holds, and formula (8) proves
Theorem~\ref{thm:matrix}.

\section{Solving the tensor section tests}\label{sec:scalars}

We now use the tensor structure. The tests in \eqref{eq:sections}
will have a particularly strong form, with one polynomially verifiable
transcript for the complete calculation. In this section, all time
bounds for deterministic calculations permit the certified factorizations
of Section~\ref{sec:setup}.

\begin{proposition}\label{prop:fields}
For $A\subset R$ commutative reduced and unital and $r\in G$, one
can compute the number of comparisons in $r A^\times$ for the input
of Theorem~\ref{thm:TI}. One may also test whether a monomial in
embedded scalar coordinates is constant on a nonempty solution set
and compute its value if constant. The fields in the test monomial
and its evaluation field must have polynomially bounded explicit degrees.
\end{proposition}

\subsection{Equations on units of a commutative reduced algebra}

Let $A$ be such a unital algebra of block diagonal matrices. For a translate
$rA^\times$ pull the target back by $r$ and divide all required character values
by the known characters of $r$. Split $A=\prod_i E_i$. By its idempotents and
field bases, the named spaces are sums of copies of $E_i$ acted on by one variable
$x_i\in E_i^\times$ per field. Dual copies use inverse multipliers via trace
duality. The trace pairing is nondegenerate since the trace polynomial over
size $Q$ of degree-$e$ field data is nonzero of degree $Q^{e-1}<Q^e$, and multiplication
by any nonzero element is bijective.

Split the tensor product of the slot fields over $k$. In each factor the action
is multiplication by a monomial in the embedded variables. Impose equal zero
patterns and, for nonzero coordinates, the monomial equation prescribed by the
ratio of target and source. Allow repetitions and different embeddings. On a
named space the determinant is the product of the field norms raised to their
copy multiplicities. The norm from a field $E$ to $k$ is the power $(|E|-1)/(|k|-1)$.
Thus determinant products use only individual powers into the ground field even
for long lists.

We need the number of solutions and a procedure to test constancy and find the
constant value of any additional local monomial on a nonempty solution set.
This also applies to ratios on two field components tensored over the prime
field, as in the projection argument for graded sections. All local field degrees
are polynomial by the dense size bound given below, including the charged ground-field
degree.

\subsection{Coordinating embeddings and prime components}

Use all degrees over $\mathbb F_p$. Include the variable, row and test fields
in a calculation. For each prime dividing a degree, find the maximum power of
that prime dividing any such degree. In the first field with degree divisible
by that power take the subfield of that power degree by Frobenius fixed spaces.
Take the lower powers as nested fixed subfields in it. Use the tensor product
of the prime-power pieces in prime order to model each requested degree. Coprime
degrees are linearly disjoint over the prime field, so the products are fields.
Inclusions for divisibilities commute and intersections are modeled by gcd degrees.
This statement can be seen by considering all the prime-power towers inside
an algebraic closure. Construct only the needed degrees and divisors.

Identify each presented field with its model by splitting their tensor product
over the prime field and using the first component and its two inclusions. Any
specified embedding is now standard inclusion followed by a known power of prime-field
Frobenius, found by basis comparisons. For a norm or any other power landing
in a smaller subfield, use the given embedding of that subfield into the larger
field to undo its Frobenius offset after taking the power. The same convention
handles all changes of coordinates. No global splitting field of the input is
constructed.

For comparing geometric characters, fix the identification of $k$ once. For
each presented extension $E/k$ adjust its preliminary identification by the
first prime-field Frobenius power making its restriction to $k$ the fixed identification
followed by the model inclusion. Such a power exists since restriction of finite-field
automorphisms to the subfield is onto. The geometric positions belonging to
$E$ are exactly the $[E:k]$ further twists by powers of $q$. Character comparisons
between two positions use the field of degree the least common multiple of the
two degrees, bounded by their product. An uncorrected prime-field identification
could compare the wrong embeddings. For prime-field linear projection weights
retain the actual prime-field twists of each map instead.

Factor the unit orders of the fields by the certified rule. For one prime $s$
occurring in them write $m_e$ for the $s$-part of $p^e-1$, and take $M=s^a$
the largest such part, attained at degree $f$. Every field element used as a
multiplier is nonzero. Extract its $s$-part by the exponent congruent to one
modulo the primary order and to zero modulo the complementary order. The component
at degree $e$ lies in the intersection field of degree $\gcd(e,f)$ because
\begin{equation*}
 m_e\mid\gcd(p^e-1,p^f-1)=p^{\gcd(e,f)}-1 .
\end{equation*}
Move it into the degree-$f$ field through this intersection using linear systems.
Hence all equations for this prime can be treated in the cyclic subgroup $\mu_M$
of that one field. Include all Frobenius offsets as powers in the equations.
A variable of component order dividing $m_e$ is parametrized by $y^{M/m_e}$
with $y\in\mu_M$. The substitution is onto with constant fiber $M/m_e$.

\subsection{Diagonalization and character tests}

The exponents now form a matrix $D$ over $\mathbb Z/M\mathbb Z$. In each unprocessed
rectangle choose an entry with least $s$-valuation among its nonzero entries.
Move it to the first position and scale its row by a unit to make it $s^j$.
It divides every remaining entry, so row and column additions clear its column
and row. Continue on the smaller rectangle until all remaining entries vanish.
Row operations transform right sides by the corresponding multiplicative combinations.
Column operations are invertible substitutions on $\mu_M$ variables. Keep the
transformation matrices reduced modulo $M$. Every integer has polynomial bit
length.

A diagonal equation $y^{s^j}=b$ has $s^j$ solutions if $b^{M/s^j}=1$ and none
otherwise. A zero row requires one on its right side and each free variable
gives $M$ choices. Divide this explicit count by the product of substitution
fiber sizes, then multiply over primes. All divisions are of computed integers.
An empty collection of prime factors means all the relevant unit groups are
trivial.

For the test monomial let $w$ be its exponent row after substitution. Its value
on a nonempty fiber is constant precisely when it annihilates the homogeneous
kernel. In diagonal coordinates this means divisibility by the pivot power in
every pivot column and zero in each free column. Equivalently $w=uD\bmod M$
for some row $u$, obtainable by the same operations. The value is the product
of the equation right sides raised to $u$, with any known constant factor restored.
Descend through the intersection field for the test field, undo the embedding
conventions and combine the prime components. This also checks whether two power
characters in different embeddings agree, by testing a ratio for constant value
one.

All steps have polynomial bit cost after the unique transcript. In particular
the number of attempted subgroup generators, representatives or flags is never
an input to this routine. Only the displayed matrices, bases, local fields and
equations of one witness branch are processed. Unsuccessful searches inside
a known polynomial-size list use a fixed deterministic order, with every requested
factorization certified only once per call. The argument allows arbitrary binary
characteristic and unbounded extension degree in the stated representation.

\begin{example}[A simultaneous norm and embedding condition]
Let $E/k$ have degree two, with $|k|=q$, and require
$x^{q+1}=b$ and $x^{q-1}=c$ for $x\in E^\times$, $b\in k^\times$,
$c\in E^\times$. The first equation prescribes the determinant on
one $E$-copy. The second compares the two embeddings. On any nonempty
solution set $x^2=b/c$ is constant. The size of that set is
$\gcd(q-1,q+1)$, since the quotient of two solutions must lie in
both power kernels. In odd characteristic this still leaves a common
sign. The computation of a constant monomial therefore does not
require selecting one of the possible roots for $x$. This is exactly
the distinction exploited by the diagonal algorithm.
\end{example}

\subsection{Bit cost and variable tensor order}

For variable tensor order, discard zero-dimensional words first. For remaining
slot dimensions $n_1,\ldots,n_f$ a full array has $D=\prod_i n_i$ entries. Each
local tensor product of module fields over $k$ has dimension at most $D$, because
the degree for each field copy is bounded by the corresponding slot dimension.
Split these products over $k$ before restricting to the prime field. The additional
prime-field linear maps in graded lifting use just two components and have dimension
at most $[k : \mathbb F_p]^2 DD'$ for table lengths $D,D'$. The sum of the local
field dimensions within a table is its full dimension. The sum of slot dimensions
bounds the level spread. The slot list pays for repeated slots of dimension
one. Thus the polynomial exponent need not depend on arity. This argument does
not cover succinctly encoded arrays.

For completeness the size bound also controls the decompositions
rather than just their final summands. Decompose a tensor product one
slot at a time. When a module occurs with multiplicity, include a
separate copy for each basis position of its multiplicity space.
The sum of the dimensions of the intermediate factors is bounded by
the product of dimensions already used. All remaining slot dimensions
are positive, so even the largest intermediate product is at most the
final dense size. There are as many rounds as there are slots.
The number of field degrees required for constructing compatible models
is polynomial. No computation takes a tensor product over the list of
\emph{all} rows of equations. Binary powering handles negative exponents
by taking inverses first, and the number of simultaneous norm factors
is charged by the input list of exponents. This proves
Proposition~\ref{prop:fields}.

\begin{proof}[Proof of Theorem~\ref{thm:TI}]
Apply Proposition~\ref{prop:fields} once to the original comparison and
also to source self-comparison with homogeneous determinant targets. In
each case use the prescribed reference matrix $r$, or the identity for
the subgroup order. This supplies every test in \eqref{eq:sections}
with a unique calculation. Tensor transport by a given tuple of matrices
takes polynomial time by applying the matrices on successive slots, with
inverse transposes on dual slots. Multiplication of the determinant
characters proves the required coset condition. Theorem~\ref{thm:matrix}
therefore gives the claimed signed sum.
\end{proof}

\section{Consequences and extensions}\label{sec:apps}

\subsection{Counting consequences}

\begin{corollary}
The languages in Theorem~\ref{thm:TI} are low for $\Gap$ and
$\mathsf{PP}$. Every language polynomial-time Turing reducible to
these languages belongs to $\SPP$. Given an additional binary input
$m\ge2$, there is an unsigned polynomial-time witness predicate with
count zero on no instances and congruent to one modulo $m$ on yes
instances.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:bits} to a gap computation with adaptive decision
queries. This simulates every query including negative answers. Taking
the positivity test for such a gap gives the assertion for
$\mathsf{PP}$, and a deterministic oracle computation of a bit is
a special case. These are the usual lowness consequences~\cite{FFK}.

For the modular assertion use the zero-constant-term expansion from
Section~\ref{sec:arith}. In every term, separately enforce on the outer
$X$-decoration either actual membership in $X$, or the verified
nonemptiness of a translate intersection. These two tests are available
with unique transcripts by Proposition~\ref{prop:fields}. Require the
algebra to be commutative, reduced and unital and the proposed reference
to be invertible before testing the translate. These are ordinary
checks. Thus even a wrong guess about a different, signed intermediate
quantity cannot create a witness on a negative instance. Convert a
negative sign to $m-1$ copies using one binary tag, retain a positive
sign once and omit zeros. The count has the asserted properties.
\end{proof}

In particular the languages belong to every fixed
$\mathsf{Mod}_m\mathsf P$ for $m\ge2$, including $\oplus\mathsf P$.
The count is for an auxiliary family of witnesses. It need not be the
order of the comparison coset. Neither generation of all stabilizers
nor exact evaluation of their orders follows from the decision bit
by this argument.

\subsection{Shared maps and structures}

\begin{corollary}\label{cor:algs}
Over the same varying fields the following decision problems have a
uniform $\SPP$ test, also with simultaneous determinant prescriptions
on the listed changes of basis.
\begin{enumerate}
\item Isomorphism of finite-dimensional algebras given by structure
constants, with any additional specified linear operations or marked
elements. In particular this applies to associative and Lie algebras.
\item Equivalence of systems of bilinear maps with prescribed sharing
of all input and output spaces, and equivalence of matrix spaces under
left and right actions, conjugacy or congruence.
\item Comparison under simultaneous preservation or transport of
listed bilinear forms, with optional shared similitude factors. These
forms may be degenerate. Named vectors and flags can be required to
correspond at the same time.
\end{enumerate}
\end{corollary}
\begin{proof}
Write a product $V\times V\to V$ in $V^*\otimes V^*\otimes V$.
Transport to another such product is exactly the identity
$g(xy)=g(x)g(y)$ using the target product on the right. Add linear
operations as tensors in the corresponding Hom spaces and elements as
single slots. Algebra identities, if required as validity checks, can
be verified directly for associativity, the alternating bracket
condition and Jacobi by tests on a basis and bilinear expansion.

For matrix spaces choose bases by echelon reduction and first compare
their dimensions. If $M_1,\ldots,M_d$ is a basis, use the tensor
$\sum_j M_j\otimes e_j$ with an extra free $\GL_d$ action. A
change on the matrix slots carrying one span to the other induces
a change of basis on the span. The inverse transpose of that basis
change on the extra slot gives equality of the tensors, and conversely
equality forces equality of the transformed spans. Independent spaces
give left and right actions, a space and its dual give conjugacy, and
two occurrences of the same dual give congruence. Alternating spaces are
allowed in every characteristic. Using the extra action instead of
fixing the slice labels is essential.

Include a pairing itself as a two-slot tensor. In particular specifying
a fixed nondegenerate alternating form on a space restricts its change
of basis to the corresponding symplectic group. This gives a direct
section argument in the setting of~\cite{Hyperbolic}. For each independent
similitude factor introduce a named line acted on by a scalar. Insert
this line or its dual in every tensor scaled by that factor with the
required sign of the exponent. Products of these scalar parameters
are determinant characters of lines. Requiring a subspace to be
transported amounts to transporting an injection from a space of its
dimension, with a free change of basis on the domain. Each member of a
flag uses a separate injection. All introduced dimensions and table sizes
are polynomial, and forgetting the auxiliary changes preserves
existence.
\end{proof}

\subsection{Twisted slots and formal forms}

\begin{corollary}
A tensor slot may use $g_i^{(p^f)}$ or its inverse transpose with $f$
given in binary, where the power is entrywise. The theorem therefore
includes systems of sesquilinear forms with specified field twists.
Dense formal polynomial forms of any fixed degree can also be included,
with simultaneous changes on the variables and a free change on a tuple
index.
\end{corollary}
\begin{proof}
Reduce $f$ modulo $[k:\F_p]$. In the section test for a twisted slot,
if $x$ acts by multiplication on a copy of $E/k$, then the entrywise
twisted matrix acts in the correspondingly twisted basis by multiplication
by $x^{p^f}$. Indeed $z\mapsto z^{p^f}$ is a semilinear isomorphism
on $E$ extending the specified twist. Applying it to the original
basis gives the required basis for multiplication by $x^{p^f}$.
Thus the new factors still give monomials in the scalar variables.
The inverse case follows by duality. This covers unitary restrictions
by prescribing the Hermitian pairing, as well as orthogonal restrictions
specified by a symmetric bilinear form in odd characteristic.

For a formal degree-$d$ polynomial, use
$\operatorname{Sym}^d(V^*)$ as a quotient of the tensor power by
permutation differences. This description avoids any division by $d!$.
Here is an explicit section calculation which also works when the
characteristic divides $d!$. Decompose the tensor power into copies of
local fields with their monomial actions, as in
Proposition~\ref{prop:fields}. Permutations of slots permute the
summands, inducing field isomorphisms on them. Indeed these maps arise
by permuting the tensor factors of field algebras and their copy
indices. Work one orbit of summands at a time. Identify each summand
with a fixed representative $E$ via a chosen permutation. The remaining
relations are
\[
                         z-\sigma(z),\qquad \sigma\in\Gamma ,
\]
where $\Gamma$ is the image on $E$ of the stabilizer of the
representative. These automorphisms fix $k$. The multiplier of the
representative lies in $E^\Gamma$ because the scalar action commutes
with the permutations. The quotient by the displayed differences is
therefore an $E^\Gamma$-space with scalar action by the same multiplier.
Compute the fixed field and the quotient by linear algebra and choose a
basis of the quotient over that field. This operation is valid even if
the averaging operator for $\Gamma$ would require division by zero.
The multiplier is a monomial evaluated in $E$, so equations between
nonzero coordinates can be imposed there after embedding their ratios
from $E^\Gamma$. With an extra tuple slot one may include its field
factor in the original tensor decomposition and leave that slot fixed
under the permutations. Since $d$ is fixed, the tensor power and the
permutation list are polynomial in the input. This proves the section
tests and the result by Theorem~\ref{thm:matrix}.
\end{proof}

Formal equality in this assertion is important over small fields. For
quadratic forms in characteristic two the pure square coefficients
are retained. In particular, choosing bases of two spaces of quadratic
forms and allowing the tuple index to move gives the decision bound
for equivalence of such spaces. For ordered tuples a different
deterministic method is given in~\cite{Quadratic}.

\paragraph{Limitations.}
The proofs charge all dimensions and use dense arrays. They require a
common presented ground field. The fixed-degree qualification for
formal polynomial forms concerns the expansion to a tensor power and
is separate from the unrestricted order of ordinary dense tensors.
The argument gives no decision bound over infinite fields, and no
oracle reduction from special-linear to ordinary tensor comparison.

\section{When matrix membership alone suffices}\label{sec:bounded}

The role of the dense data in our proof is to give section tests with
unique transcripts in \emph{binary} characteristic. In bounded
characteristic the separation between the group calculation and the
tensor calculation has another consequence. It applies even when the only
description of the input is a circuit recognizing the comparison set.
This section is independent of the proof of Theorem~\ref{thm:TI}.

\begin{theorem}\label{thm:smallchar}
Let $G$ be as in Theorem~\ref{thm:matrix} and assume the characteristic
is at most a fixed polynomial in the input length. Suppose $X\subseteq G$
has available membership and is promised empty or a left coset of some
subgroup. Then $[X\ne\varnothing]$ is available. No separate subgroup
predicate is required. The conclusion also holds with unbounded
characteristic if an explicit model and a multiplicative generator of the
field of size $q^i$ are supplied for every $1\le i\le n$.
\end{theorem}

\subsection{Cosets in abelian groups}

Suppose a polynomial list generates a finite abelian group $T$ and the orders
$m_i$ of the listed elements are available. The product of the cyclic coordinate
groups maps onto $T$ by multiplying the prescribed powers. For any coset predicate
on $T$, work on its inverse image in
\begin{equation*}
 D=\prod_{i=1}^s\mathbb Z/m_i.
\end{equation*}
The inverse image is empty or a coset, regardless of relations among the listed elements.

For clarity, a subgroup $V\le D$ has a unique short triangular code. Consider
the elements zero before coordinate $i$. Their $i$-th coordinates are generated
by a unique positive divisor $d_i\mid m_i$, with $d_i=m_i$ for a zero projection.
At each nonzero projection choose a row leading at $i$ with entry $d_i$, reduced
at later coordinates $j$ to $[0,d_j)$. Reduction by subtracting later rows in
order proves existence. The first difference of two possible rows proves uniqueness.
Sift by clearing the coordinates in order, requiring divisibility and zero remainder.
Verify that each row multiplied by $m_i/d_i$ sifts into the later rows. By descending
induction this gives the claimed subgroup and order $\prod_i m_i/d_i$. A coset
has exactly one representative reduced at all coordinates. These operations
cost polynomial time in the total bit length.

For a nonempty inverse image $Y=y+V$, guess $y\in Y$ and a strict chain
\begin{equation*}
 V_0<\cdots<V_j\le V .
\end{equation*}
Require $y$ reduced modulo $V_0$ and check each row $w$ by $y+w\in Y$. Verify
strict containment by sifting and orders. Give the chain sign $(-1)^j$. At fixed
$y,V_0<V$, appending or deleting $V$ cancels the sum. Precisely one reduced
$y$ survives, with singleton chain $V_0=V$. The empty case has no witnesses.
Filtering by a bit of $y$ or the code of $V_0$ thus gives that bit of the survivor,
and in particular produces an actual point in the original coset. Chain length
is bounded by one plus the bit length of $|D|$. For a subgroup predicate on
$T$ its order is $|V||T|/|D|$, using explicit orders if $|T|$ is known. This
calculation uses no inverse of the coordinate map.

\subsection{Supplying the coordinates}

For a field $E$ of degree $s$ over $\mathbb F_p$, take a field generator $\alpha$
over $\mathbb F_p$. One deterministic choice uses, for every maximal prime-power
divisor of $s$, an element of that degree and adds these elements. Choose it
in the corresponding subfield outside the unique maximal proper subfield by
linear algebra. If a Frobenius power fixes the sum, its difference on each summand
is in the intersection of its field with the compositum of the other fields,
hence in $\mathbb F_p$. A nonzero difference there requires the order of that
automorphism on the summand field to be divisible by $p$, possible for at most
one summand. The differences sum to zero so all vanish. This proves generation.
For $s=1$ use the ground field itself.

Take the least positive $d$ with $p^d>s^2$. If $d\ge s$, list all nonzero elements
of $E$, since $p^s\le p^d\le p s^2$. Otherwise list all nonzero values at $\alpha$
of monic degree-$d$ polynomials over $\mathbb F_p$. They generate $E^\times$
by Lu, Wan, Wang and Zhang~\cite[Lemma 7 and Theorem 8]{LWWZ}. Indeed their
smaller set of primary polynomials already suffices under $s<p^{d/2}+1$. This
is the only input of a character-sum estimate. The cost is polynomial in $p,s$,
so is polynomial in the specified input size when $p$ is polynomially bounded.
Orders follow by powers using a certified factorization of $|E^\times|$. For
$A$ a product of fields use each list in its own component with ones elsewhere.
Apply the preceding signed calculation to any translate test on $A^\times$.

For a supplied model and multiplicative generator, transfer the generator
to a factor of the corresponding degree using the ordered isomorphism of
Lemma~\ref{lem:span}. The degree over $k$ of every field factor is at
most $n$, since each acts on a nonzero summand of the original faithful
module. Verifying a generator uses certified factorization of the unit
order and one powering check per prime divisor. Thus, with these extra
inputs, the same abelian calculation works in arbitrary characteristic.
No such generator is used for the unrestricted tensor theorem.

\subsection{Creating the missing subgroup predicate}

\begin{proof}[Proof of Theorem~\ref{thm:smallchar}]
First suppose $H$ is given by membership and $X$ is empty or $gH$.
For any $r,A$ in \eqref{eq:sections}, the set of $t\in A^\times$
with $rt\in X$ is empty or a coset of $H\cap A^\times$. The same
holds on replacing $X$ by $H$. Apply the abelian calculation to all
three tests and then Theorem~\ref{thm:matrix}.

To drop the membership assumption we must be careful where the group
tests are used. For a nonempty $X$ any \emph{one} known $x\in X$
supplies a valid subgroup predicate $h\mapsto[xh\in X]$. Guessing $x$
freely throughout a signed computation would introduce an extra
multiplicity. Instead work within each local count $F_a$ of
Section~\ref{sec:arith}, where an $X$-orbit is already required.

When the outer prime is defining or at most $n$, use the matrix
representative of $X/P$ (with $P$ the initial subgroup of the flag
for small primes) as $x$. Guess the subgroup code and this representative
together. Test $x\in X$, and use that same $x$ to implement all
membership tests of the hidden subgroup on this branch, including the
inner counts. No verifying computation with access to $H$ is necessary
to guess the string encoding the code. Check it after the membership
predicate is available.

When the outer prime is different from $p$ and exceeds $n$, the
decoration uses a subspace $rA$ and a tag. The reference $r$ is
determined by the subspace. Use the abelian calculation on
$\{t\in A^\times:rt\in X\}$ to test nonemptiness and obtain a preferred
$t$ as available bits. It needs only the predicate of $X$. On a
positive test use $x=rt$ to implement membership in $H$ throughout
that branch. The tag range is now determined by the same subgroup
order test as before. This includes the case of an outer prime two
when $n=1$ and $p\ne2$.

If $X$ is nonempty, all these implementations give the same subgroup
predicate on truthful transcripts. The surviving multiplicities of
the local counts therefore coincide exactly with those of
Section~\ref{sec:arith}. If $X$ is empty, every attempted outer
decoration has zero contribution before any further tests depending on
the subgroup. Lemma~\ref{lem:bits} permits the remaining computations
to be conditional on success of that first test. The correction (8)
now gives the result. In this application signed membership tests may
leave witnesses of opposite signs on negative instances, so the
stronger unsigned assertion made for tensor data is not required.
\end{proof}

\appendix
\section{A direct lifting proof for tensors}\label{app:lift}

Proposition~\ref{prop:graded} uses signed subroutines to obtain the
section tests on the associated graded space. For the tensor problem
one can obtain these tests directly with unique transcripts. This gives
an alternative proof of the case $\ell=p$ in Section~\ref{sec:normal}
and explains why passing to a graded space costs no factor for
unipotent lifts.

\begin{proposition}
Let $H$ be the homogeneous tensor stabilizer, with determinant
conditions, of Theorem~\ref{thm:TI}. For arbitrary specified split flags
the order of $K=H\cap U$, membership in $Q=\pi(H\cap B)$ and the
two tests of Proposition~\ref{prop:graded} can be computed in polynomial
time given only the unique field transcripts of Section~\ref{sec:setup}.
\end{proposition}

\subsection{Displacements of the unipotent group}

Reverse the levels so $U=1+J$ for the algebra $J$ of strictly level-raising
block matrices. Give duals reversed levels and tensor words additive levels.
On the direct sum of the tensor tables $W=\bigoplus_i W_i$, every $u-1$ for
$u\in U$ strictly raises levels. Use $\mathbb F_p$ for all additive operations.

For the combined table $x$ let $U_i(x)$ fix it below level $i$. The displacement
\begin{equation*}
 d_i^x:U_i(x)\longrightarrow W_i,\qquad u\longmapsto(ux-x)_i
\end{equation*}
is additive by the raising property, with kernel $U_{i+1}(x)$. Denote the image
by $D_i^x$. Refine powers of $J$ by a full prime-field vector flag. For successive
terms $I>I'$ one has $JI+IJ\subseteq I'$. Ordered basis lifts $1+a$ in increasing
depth therefore give unique product coordinates with exponents from zero through
$p-1$. To impose one additive coordinate kernel take the last lift with nonzero
coordinate, right multiply earlier lifts by powers of this lift to clear their
coordinates, and delete the selected lift. If all vanish do nothing. Surviving
leading positions are unchanged, so ordered products remain distinct and have
precisely the kernel size. Iterate on coordinates. Generator images span the
displacements and linear systems followed by binary powers lift any requested
displacement.

This computes $|H\cap U|$ since determinants are trivial on $U$. Equality with
$|P|$ suffices after containment. To decide membership in $Q$ pull back the
target by the block diagonal lift of the graded matrix and correct determinant
conditions. When levels below $i$ agree solve for a displacement giving agreement
in level $i$ and apply a lift. All solutions through that level differ by the
next stabilizer on the updated data. This decides existence without counting
lifts.

\subsection{Graded torus sections}

For a prescribed commutative reduced unital graded block algebra $A$ and $a\in
G_{\rm gr}$ we need existence in $Q\cap aA^\times$ and field-monomial equations,
orders and weight tests for $Q\cap A^\times$. Write $T=A^\times$. Pull back
the target by the block diagonal lift of $a$ and divide every determinant target
by the corresponding character of that lift. The remaining unipotent factor
has determinant one. Decompose $A$ into field factors and the vertices into
field copies. Then each $W_i$ decomposes into field components carrying monomials
in embedded field units by trace duality on duals and splitting tensor products
of slot fields over $k$. Determinants use the corresponding norms with module
multiplicities.

Use the following simultaneous normalization over the prime field. Maintain
tables $x,y$ changed separately by $U$ and a solution coset $C_i\subset T$ given
by monomial equations. It consists of the $t$ satisfying determinant conditions
and sending the current $x$ to $y$ below level $i$, and equally of those admitting
such a lift $ut$. Initially impose just determinants. Stop upon emptiness.

For $t\in C_i$ we have $tD_i^x=D_i^y$ by conjugation since $tx-y$ starts in
level $i$. Lifting through this level is equivalent to $y_i-tx_i\in D_i^y$.
Write $C_i=t_0 S$. Average any prime-field projection onto $D_i^x$ by conjugation
under $S$, obtaining $B_x$, and transport it by $t_0$ to obtain $B_y$. The average
exists since $p\nmid |S|$ and remains a projection as every summand has the
same image and fixes it pointwise. Thus $B_y t=t B_x$ throughout $C_i$. The
identity $tD_i^x=D_i^y$ follows explicitly because $tut^{-1}$ acts on $y-tx$
by the identity in level $i$ modulo higher levels. Consequently the displacement
of $tut^{-1}$ on $y$ there is $t$ times that of $u$ on $x$. The inverse inclusion
follows with $t^{-1}$.

Neither $t_0$ nor a list of $S$ is needed. Split the space of \textbf{prime-field}
linear maps between components $E,F$ as $F\otimes_{\mathbb F_p}E$ by trace duality
and then into fields. Each conjugation weight is an output multiplier divided
by an input multiplier with the indicated embeddings, including prime-field
Frobenius twists. The average retains precisely components where this weight
is constant on $C_i$, killing all others by character summation. For $B_y$ multiply
retained components by those constants.

Change each table by its own element of $U_i$ with displacement $-B_x x_i$ or
$-B_y y_i$. The new discrepancy is $(1-B_y)(y_i-tx_i)$, zero exactly when the
old discrepancy lay in $D_i^y$. Thus the new equality characterizes liftability
at that level. The changes fix earlier levels. Impose it componentwise by zero-pattern
tests and monomial equations. Indeed if the old lift is $ut$, then after the
changes $x'=u_x x$ and $y'=u_y y$ the new lift is $u_yu(tu_x^{-1}t^{-1})t$.
Its first factor before the final $t$ is in $U$, and the change is reversible
even on truncated levels since these maps preserve the filtration. At termination
the equations describe exactly the graded solutions, each counted once.

\subsection{Verifying the complexity of the projection}

The spaces $D_i^x$ in this proof are prime-field spaces. For instance,
over an extension field the simultaneous stabilizer of earlier levels
can be specified by relations involving additive powers. The image
of that stabilizer under an additive map may be closed only under
$\F_p$-scalars. The use of $\F_p$ in forming
$\operatorname{Hom}_{\F_p}(E,F)$ ensures the projection procedure
does not assume the stronger linearity.

To see explicitly why the splitting of this Hom space works, identify
$f\otimes e$ with the map $z\mapsto f\operatorname{Tr}_{E/\F_p}(ez)$.
Conjugating by scalar actions with multipliers $\lambda_F,\lambda_E$
acts on this simple tensor by
\[
        f\otimes e\longmapsto \lambda_F f\otimes \lambda_E^{-1}e .
\]
On a field factor of $F\otimes_{\F_p}E$ this is multiplication by
the ratio of the two embedded multipliers. A nontrivial character on
$S$ has sum zero by multiplying the sum by a value different from
one. A trivial character contributes one after averaging. Consequently
the projection can be computed by keeping the constant ratio components
and multiplying by the constants only for the transported projection.
Proposition~\ref{prop:fields} supplies exactly these tests, with embeddings
over $\F_p$ and the actual twists retained. There is no imposed
identification over $k$ in this tensor product.

The accumulated equations use the same variables for $T$ throughout.
Each table coordinate at each level contributes at most one further
equation after decomposition. All displacements are computed from lists
of polynomial length, and there are only polynomially many levels. The
prime-field Hom spaces involve two local factors at a time. Their size
bound was checked in Section~\ref{sec:scalars}. The procedure returns
equations on graded elements alone. Counting their solutions counts
each such element once, independently of the number of lifts, proving
the proposition.

\paragraph{Disclosure.}
The mathematics and text were developed primarily with AI assistance.
OpenAI Codex assisted with proof development, drafting, literature
searches and manuscript review. No formal verification or independent
peer review is claimed.


\begin{thebibliography}{99}
\bibitem{AKS} M.~Agrawal, N.~Kayal and N.~Saxena.
PRIMES is in P. \emph{Annals of Mathematics} 160 (2004), 781--793.
\doi{10.4007/annals.2004.160.781}.

\bibitem{AK} V.~Arvind and P.~P.~Kurur.
Graph isomorphism is in SPP. \emph{Information and Computation}
204 (2006), 835--852. \doi{10.1016/j.ic.2006.02.002}.

\bibitem{AV} V.~Arvind and N.~V.~Vinodchandran.
The counting complexity of group-definable languages.
\emph{Theoretical Computer Science} 242 (2000), 199--218.
\doi{10.1016/S0304-3975(98)00218-7}.

\bibitem{CGQTZ} Z.~Chen, J.~A.~Grochow, Y.~Qiao, G.~Tang and C.~Zhang.
On the complexity of isomorphism problems for tensors, groups, and
polynomials III: actions by classical groups. \arx{2306.03135}.

\bibitem{CR} C.~W.~Curtis and I.~Reiner. \emph{Representation Theory of
Finite Groups and Associative Algebras}. Interscience, 1962.

\bibitem{FFK} S.~A.~Fenner, L.~Fortnow and S.~A.~Kurtz.
Gap-definable counting classes. \emph{Journal of Computer and System Sciences}
48 (1994), 116--148. \doi{10.1016/S0022-0000(05)80024-8}.

\bibitem{Almost} D.~Ganz. Almost-all order-four tensor isomorphism,
characteristic-zero odd-order inversion obstructions, and partitioned
order reductions. \hx{2612.04214v1}.

\bibitem{Hyperbolic} D.~Ganz. Hyperbolic embeddings for tensor
isomorphism: symplectic equivalence, degeneration depth and orbit
equations. \hx{2612.06535v1}.

\bibitem{Quadratic} D.~Ganz. Isometry of quadratic tuples in
characteristic two. \hx{2612.01549v1}.

\bibitem{GT} V.~Goenka and A.~Thakkar.
Two primes suffice for definable graph canonisation. \arx{2611.29358}.

\bibitem{GQ} J.~A.~Grochow and Y.~Qiao.
Isomorphism problems for tensors, groups, and cubic forms:
completeness and reductions. \arx{1907.00309}.

\bibitem{HL} A.~Hulpke and S.~Linton.
Total ordering on subgroups and cosets. In \emph{ISSAC 2003},
156--160.

\bibitem{Isaacs} I.~M.~Isaacs. \emph{Finite Group Theory}.
Graduate Studies in Mathematics 92, American Mathematical Society, 2008.

\bibitem{JM} M.~W.~Jacobsen and J.~M.~M{\o}ller.
Euler characteristics of $p$-subgroup categories. \arx{1007.1890}.

\bibitem{LN} R.~Lidl and H.~Niederreiter.
\emph{Finite Fields}, 2nd ed. Encyclopedia of Mathematics and its
Applications 20, Cambridge University Press, 1997.

\bibitem{LWWZ} M.~Lu, D.~Wan, L.-P.~Wang and X.-D.~Zhang.
Algebraic Cayley graphs over finite fields. \arx{1303.3449}.

\bibitem{Luks} E.~M.~Luks.
\href{https://ix.cs.uoregon.edu/~luks/solmatgrp.pdf}{Computing in
solvable matrix groups}. In \emph{FOCS 1992}.

\bibitem{Pak} I.~Pak. Counting subgroups and conjugacy classes of
permutation groups. \hx{2611.01433v2}.

\bibitem{PZ} I.~Pak and S.~W.~Zhang.
Computational complexity of counting I. Groups, graphs and orbits.
\arx{2612.26025}.

\bibitem{QZ} Y.~Qiao and C.~Zhang.
Testing isomorphism of finite groups in time polynomial in the group
order. \arx{2612.33273}.

\bibitem{Serre} J.-P.~Serre.
\emph{Linear Representations of Finite Groups}. Graduate Texts in
Mathematics 42, Springer, 1977.

\bibitem{St} B.~Steinberg.
Contractibility of the orbit space of the $p$-subgroup complex via
Brown--Forman discrete Morse theory. \arx{2303.07882}.

\bibitem{Sym} P.~Symonds.
\href{https://ems.press/content/serial-article-files/42802}{The orbit
space of the $p$-subgroup complex is contractible}.
\emph{Commentarii Mathematici Helvetici} 73 (1998), 400--405.

\bibitem{TTW} T.~Thierauf, S.~Toda and O.~Watanabe.
\href{https://image.informatik.htw-aalen.de/~thierauf/Papers/GapP.pdf}{On
closure properties of GapP}.

\bibitem{V} N.~V.~Vinodchandran.
Counting complexity of solvable black-box group problems.
\emph{SIAM Journal on Computing} 33 (2004). \doi{10.1137/S0097539703420651}.

\bibitem{Webb} P.~J.~Webb.
\href{https://www-users.cse.umn.edu/~webb/Publications/a-local-method-in-group-cohomology.pdf}{A local method in group cohomology}.
\emph{Commentarii Mathematici Helvetici} 62 (1987), 135--167.
\end{thebibliography}
\end{document}